\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,amsthm,mathrsfs}
\usepackage[margin=0.9in]{geometry}
\usepackage{graphicx,booktabs,array,enumitem,microtype,xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[section]{placeins}
\usepackage{needspace,verbatim}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{tikz}
\usepackage{fancyhdr}
\setlist[itemize]{topsep=3pt,itemsep=2pt,leftmargin=1.5em}
\setlist[enumerate]{topsep=3pt,itemsep=3pt,leftmargin=1.8em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\rf}{\mathrm{sym}}\newcommand{\cT}{\mathcal T}
\newcommand{\cM}{\mathcal M}\newcommand{\cA}{\mathcal A}
\graphicspath{{assets/}}
\hypersetup{pdftitle={A matching formula for the multidimensional octahedron recurrence},pdfauthor={}}
\title{A matching formula for the multidimensional\\octahedron recurrence}
\author{Hariharan Narayanan\thanks{School of Technology and Computer Science,\\ Tata Institute of Fundamental Research, Mumbai}}\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove an explicit matching formula for the multidimensional
octahedron recurrence on a simplex of dimension $k+1$, with initial
data on a two-dimensional fan of $k$ triangular panels. The usual
octahedron relation is imposed simultaneously for every ordered
quadruple of coordinate directions. The case $k=2$ is three-dimensional;
$k>2$ gives the higher-dimensional system. The value at a target
point is a maximum over lozenge tilings of a domain cut out of the fan.
Every middle panel has one concave notch. A tiling is scored by local
rhombus and seam terms, and the only additional term is half the sum of
two boundary heights. Danilov--Karzanov--Koshevoy's flow construction
already gives combinatorial formulas for arbitrary numbers of fan
panels \cite{DKK}. The contribution here is the explicit realization
on the initial fan, with local seam weights and the precise boundary
normalization.

The proof passes through a positive, multiplicative version of the
recurrence. A triangular network encodes each panel; disjoint paths
carry the information between panels; flag determinants identify their
partition function with the recurrence. An explicit change of weights
then gives the stated symmetric score. We separate these steps and
check the boundary cancellation, including the notch corners. The
result holds for arbitrary compatible real input data. We also give
GUE-based checks for $k=4,5,6$ and a publicly available, reproducible Lean~4
formalization of the full theorem.
\end{abstract}

\section*{AI disclosure}
This paper was generated by GPT--6 Astra using Codex with limited human guidance. No credit is claimed by the human author.

\section{Introduction}\label{sec:intro}
The multidimensional octahedron recurrence uses one local rule in many
coordinate directions: five values determine a sixth.
We realize its solution as a maximum over weighted perfect matchings
of an explicit graph on the initial fan. Danilov--Karzanov--Koshevoy
\cite{DKK} already provide flow formulas that apply to this initial-value
problem for every number of panels. Our aim is to identify a local
tiling domain and its weights, including all seam and boundary terms.

Speyer's matching theorem \cite{Speyer} concerns the
three-dimensional octahedron recurrence. Here we consider its
\emph{multidimensional} version on $\Delta_{k+1}(n)$: the relation is
imposed for every ordered quadruple of coordinate directions.
Each individual relation is three-dimensional, but for $k>2$ these
relations form a coupled system in a higher-dimensional simplex.
Our matching formula concerns the particular two-dimensional initial
fan of $k$ panels. When $k=2$ this is the ordinary tetrahedral setting;
for larger $k$, it is a initial-value problem in a higher-dimensional simplex.
Lam--Postnikov \cite[Theorem~28.5]{LamPostnikov} already establish
consistency of evolution involving membranes with the same
boundary, in their framework of the higher octahedron
recurrence.
\begin{remark}[DKK's flow formulas and the present matching model]
\label{rem:prior-work}
Danilov, Karzanov, and Koshevoy (DKK) \cite{DKK} construct standard
bases and tropical flow formulas on truncated integer boxes. The
fan used here is a special case of their fuzzy-interval basis.
Consequently, their results already give a combinatorial formula for
the tropical recurrence with arbitrary compatible fan data and
arbitrary $k$, without hive inequalities. A positive Laurent path
formula can also be extracted from their construction by a leading-term
argument; this is a consequence of their construction, not a positive
formula explicitly stated in their paper. We explain the specialization
and this deduction in Section~\ref{sec:setup} below.

Theorem~\ref{thm:general-k} identifies the recurrence value with the
particular matching graph cut directly from the original fan: it
specifies the middle-panel notches, seam singletons, symmetric local
weights, and half-cap normalization. These features, and the exact
positive identity~\eqref{eq:positive-main} for that graph, are the
contribution of the present construction. The proof builds this
realization directly and does not require a weight-preserving
identification with DKK's regular flows.

Henriques and Speyer \cite[\S1.2]{HenriquesSpeyer} discuss the broader
question of combinatorial Laurent formulas for the multidimensional
octahedron recurrence. For fan data, this question must be read in
light of DKK's results and the positive consequence just described.
The three-panel matching identity $k=3$ is proved in
\cite[Theorem~9(iv)]{NarOR}, with symmetric weights in
\cite[Theorems~48 and~51]{NarOR}. The present theorem extends that
specific local matching model to arbitrary $k$.
\end{remark}

The initial surface consists of ordered triangles
$P_1,\ldots,P_k$, all incident to one apex. Consecutive triangles share
a side. For the target considered here, one trims the first and last
panels and removes a corner region from each middle panel. These
removals produce $k-2$ concave notches. The answer has the form
\begin{equation}
 \text{value at the target}
 =\frac12(\text{left cap height}+\text{right cap height})
   +\max_{\text{legal tilings}}\{\text{sum of local scores}\}.
 \label{eq:informal}
\end{equation}
The local scores use only the prescribed heights on the fan. Lozenges
of one orientation have score zero; the other orientations have a
weight that is negative half times the slack of the rhombus inequality. Along a glued side, a tiling also chooses
which adjacent panel supplies a singleton triangle, with the
corresponding seam score. Figure~\ref{fig:four-panel-example} shows
the four-panel case.

\subsection{Tensor products and exact sampling}\label{sec:sampling}
For this motivation, write $m = k \geq 2$ for the number of factors. For dominant integral weights
$\lambda^{(1)},\ldots,\lambda^{(m)}$ of $GL_n(\mathbb C)$, let
$V_\lambda$ denote the irreducible representation of highest weight
$\lambda$. The decomposition
\[
 \bigotimes_{t=1}^{m}V_{\lambda^{(t)}}
   \cong\bigoplus_\nu V_\nu^{\oplus M^{\nu}_{\boldsymbol\lambda}}
\]
has multiplicities
\begin{equation}
 M^{\nu}_{\boldsymbol\lambda}
 =\sum_{\eta^{(2)},\ldots,\eta^{(m-1)}}
       \prod_{r=2}^{m}c_{\eta^{(r-1)},\lambda^{(r)}}^{\eta^{(r)}}
 =\#\bigl(\mathcal C_m(\boldsymbol\lambda;\nu)\cap\Z^d\bigr),
 \label{eq:tensor-multiplicity}
\end{equation}
where $\eta^{(1)}=\lambda^{(1)}$ and $\eta^{(m)}=\nu$.
Here $c_{\alpha,\beta}^{\gamma}$ is a Littlewood--Richardson coefficient,
and $\mathcal C_m$ is the polytope obtained by gluing $m-1$ ordinary hive
triangles $H_n(\eta^{(r-1)},\lambda^{(r)};\eta^{(r)})$ along their
intermediate edges. Each hive satisfies the usual rhombus inequalities;
its edge increments give the indicated weights, and one corner height
is normalized to zero. The intermediate weights vary, and $d$ denotes
the number of free coordinates. The hive rule identifies the integer
points with the multiplicity in \eqref{eq:tensor-multiplicity}.
Changing the parenthesization gives a different hive chain; tetrahedral
octahedron moves give combinatorial bijections between these integer
sets \cite{KTW}. Thus associativity of tensor-product multiplicities is
one reason to seek explicit formulas for recurrence coordinates on fans.

The correspondence also gives an exact sampler. Let
$\operatorname{GT}_{\Z,n}(\lambda)$ be the set of integral GT
patterns with dominant integral top row $\lambda$. Its cardinality is
\begin{equation}
 D_n(\lambda)=\dim V_\lambda
       =\prod_{1\le i<j\le n}
                    \frac{\lambda_i-\lambda_j+j-i}{j-i}.
 \label{eq:Weyl-dimension}
\end{equation}
The integral augmented-hive correspondence \cite{KTW,NST}, iterated
through the factors, is a bijection
\begin{equation}
 \prod_{r=1}^m\operatorname{GT}_{\Z,n}(\lambda^{(r)})
 \longleftrightarrow
 \bigsqcup_{\nu}\left[
   \bigl(\mathcal C_m(\boldsymbol\lambda;\nu)\cap\Z^d\bigr)
                \times\operatorname{GT}_{\Z,n}(\nu)\right].
 \label{eq:multiple-integral-bijection}
\end{equation}
Consequently applying the matching formula of this paper, repeatedly for each output coordinate, to independent uniform input GT patterns produces the
\emph{dimension-weighted Littlewood--Richardson measure}
\begin{equation}
 \boxed{\displaystyle
 \mathbb P\{\nu\}
 =\frac{D_n(\nu)M^{\nu}_{\boldsymbol\lambda}}
         {\prod_{r=1}^mD_n(\lambda^{(r)})}.}
 \label{eq:multiple-LR-measure}
\end{equation}
\subsection{The randomized Horn problem and cumulative spectra}
\label{sec:spectral-density}
There is a continuous counterpart. Fix strictly decreasing real spectra
$\lambda^{(1)},\ldots,\lambda^{(m)}$ and take independent Haar-distributed
$U_t\in U(n)$. Set
\[
 X_t=U_t\operatorname{diag}(\lambda^{(t)})U_t^*,
 \qquad \nu=\spec(X_1+\cdots+X_m),
\]
with eigenvalues ordered decreasingly. The randomized Horn problem asks
for the law of $\nu$. Use the same real hive-chain polytope
$\mathcal C_m(\boldsymbol\lambda;\nu)$, now allowing real edge weights,
and put
\[
 v_n(\lambda)=\operatorname{Vol}GT_n(\lambda)
   =\frac{\prod_{i<j}(\lambda_i-\lambda_j)}
          {\prod_{j=1}^{n-1}j!}.
\]
Then its density is, almost everywhere,
\begin{equation}
 p_{\boldsymbol\lambda}(\nu)
 =\frac{v_n(\nu)}{\prod_{t=1}^{m}v_n(\lambda^{(t)})}
       \operatorname{Vol}\mathcal C_m(\boldsymbol\lambda;\nu).
 \label{eq:iterated-Horn-density}
\end{equation}
The density uses $d\nu_1\cdots d\nu_{n-1}$ on the decreasing chamber
with $\sum_i\nu_i=\sum_{t,i}\lambda_i^{(t)}$. Volume uses the interior
entries of each constituent hive and the first $n-1$ coordinates of each intermediate spectrum,
with unit coordinate boxes of volume one. For $m=2$,
\eqref{eq:iterated-Horn-density} is the hive-volume formula for the Horn
density \cite{CZ,GN}. Iterating this formula proves the displayed
$m$-summand version: intermediate $v_n$ factors cancel, and integration
over the intermediate spectra produces the glued-polytope volume.
Thus integer counts and real volumes of the same glued hive geometry
describe, respectively, tensor-product multiplicities and
spectra of sums of independent invariant Hermitian matrices.

\subsection{Organization of the proof}

Section~\ref{sec:setup} states the precise formula.
Section~\ref{sec:roadmap} explains the positive identity from which it
follows. Sections~\ref{sec:network}--\ref{sec:flags} build the path model
and identify the recurrence. Sections~\ref{sec:peeling} and
\ref{sec:completion} identify the graph and its weights.
Section~\ref{sec:tropical} takes the tropical limit.
The product bookkeeping is recorded in Appendix~\ref{app:products};
the formal certificate is described in Appendix~\ref{sec:lean}.

\section{The initial fan and the matching formula}\label{sec:setup}
\subsection{The recurrence and the prescribed data}
Fix $k\ge2$ and an integer $n\ge0$. Here $k$ is the number of panels;
the simplex containing the panels has dimension $k+1$. Its lattice points are
\[
 \Delta_{k+1}(n)=\{q=(q_0,\ldots,q_{k+1})\in\Z_{\ge0}^{k+2}:
                         \textstyle\sum_tq_t=n\}.
\]
Write $e_0,\ldots,e_{k+1}$ for the coordinate vectors. The initial fan is
\[
 \Sigma=\bigcup_{t=1}^kP_t,\qquad
 P_t=\Delta_{0,t,t+1}(n).
\]
Thus $P_t$ is the triangle with vertices $ne_0,ne_t,ne_{t+1}$.
All panels share the apex $ne_0$, and consecutive panels share the edge
$[ne_0,ne_{t+1}]$. The fan is treated as this abstract glued complex.
Initial data are arbitrary real values on $\Sigma$;
compatibility means that the two descriptions of a shared point agree.

For every $i<j<r<s$ and $\lambda\in\Z_{\ge0}^{k+2}$ of coordinate
sum $n-2$, impose the relation below. Taken together, these relations
constitute the \emph{positive multidimensional octahedron recurrence}:
\begin{equation}
 X_{\lambda+e_i+e_r}X_{\lambda+e_j+e_s}
 =X_{\lambda+e_i+e_j}X_{\lambda+e_r+e_s}
  +X_{\lambda+e_i+e_s}X_{\lambda+e_j+e_r}.
 \label{eq:positive-OR}
\end{equation}
The adjective positive means that the initial variables $x_v$, and
hence all constructed $X_q$, are strictly positive. The corresponding
\emph{tropical multidimensional} recurrence is
\begin{equation}
 h_{\lambda+e_i+e_r}+h_{\lambda+e_j+e_s}
 =\max\{h_{\lambda+e_i+e_j}+h_{\lambda+e_r+e_s},
         h_{\lambda+e_i+e_s}+h_{\lambda+e_j+e_r}\}.
 \label{eq:tropical-OR}
\end{equation}
We use the same letter $h$ for the input on $\Sigma$ and its extension.
We require all ordered quadruples, including those omitting the apex
index $0$. For $k=2$ there is only the quadruple $(0,1,2,3)$, and
the simplex is a tetrahedron.

\paragraph{Specialization of DKK's construction.}
Deleting $q_0$ identifies $\Delta_{k+1}(n)$ with the upper-truncated
box
\[
 B_0^n(n^{k+1})
 =\{y\in\Z_{\ge0}^{k+1}: |y|\le n\}.
\]
In DKK's terminology, a nonzero vector is a fuzzy interval if every
coordinate strictly between its first and last nonzero coordinates
equals the corresponding box bound, here $n$. Under $|y|\le n$,
such a vector is supported on one coordinate or two consecutive
coordinates. Thus the standard basis, including zero, is exactly
the image of $\Sigma$. Relations involving direction $0$ become
DKK's TP3 relations; the others become TP4 relations. This identifies
our tropical initial-value problem with their upper-truncated-box
problem \cite{DKK,DKKpreprint}.

For $n\ge1$, the positive counterpart can be deduced as follows.
Use the Boolean grid construction in \cite[\S3.2]{DKKpreprint},
partitioning the ordered ground set into $k+1$ blocks of size $n$.
For a nonempty interval $I$ of length at most $n$, let $\#I$ be its vector of
block counts and let $\epsilon(I)$ be its excess as in
\cite[\S4.1]{DKKpreprint}. Put
\[
 z_I(t)=x_{(n-|I|,\#I)}t^{\epsilon(I)}.
\]
Set $z_{\varnothing}(t)=1$ for the empty flow and keep the apex
input separate.
The multiplicative form of the grid weights gives positive Laurent
path sums. Interval source sets have unique admissible flows, so
their values are exactly $z_I(t)$. The strict excess inequality
\cite[equation~(29)]{DKKpreprint} and the accompanying block-count
identities imply inductively that the quasi-intervals representing
non-apex fan sites have the prescribed leading
coefficients. The degree in $t$, pulled back to the truncated box,
is a tropical Pl\"ucker function zero on its standard basis; hence
it is zero everywhere. Taking $t\to\infty$ therefore preserves
both summands of every positive recurrence relation and retains
precisely the degree-zero, or regular, flows. Their sum gives a
positive Laurent formula with the prescribed fan values. The apex,
which occurs in no recurrence relation, retains its independent
input value. This argument explains why the existence of an
arbitrary-$k$ positive combinatorial formula is already a consequence
of DKK's construction; the specific local graph and normalization
in Theorem~\ref{thm:general-k} require the further identifications
proved here.

\paragraph{Relation to Lam--Postnikov.}
The recurrence raises a basic question: if we start with values on the
fan and compute the value at a new lattice point, could different
sequences of updates give different answers? Lam--Postnikov's theorem
answers this question using surfaces made of small triangles. We
describe the objects and explain why their theorem applies here.
Throughout this discussion $n\ge1$; the case $n=0$ has just one point.

\smallskip
\noindent\textbf{Allowed steps and boundary loops.}
An allowed step is a vector $e_a-e_b$, where $a\ne b$: it adds one
to coordinate $a$ and subtracts one from coordinate $b$. Such vectors
are called \emph{type-$A$ roots}. They preserve the sum of the
coordinates. A \emph{boundary loop} is a closed, ordered sequence of
lattice points, consecutive points differing by an allowed step.
The boundary of our fan is the loop
\[
 L_n:\quad ne_0\longrightarrow ne_1\longrightarrow\cdots
       \longrightarrow ne_{k+1}\longrightarrow ne_0,
\]
where each displayed side consists of $n$ steps. For example, the
first side visits $(n-r)e_0+re_1$ for $r=0,\ldots,n$.
Fixing the loop means fixing this full sequence of boundary points.

\smallskip
\noindent\textbf{Membranes and minimality.}
Imagine a disk divided into triangles, and assign to each vertex an
integer vector whose coordinates sum to $n$. Require that the labels
at the ends of every edge differ by an allowed step, and that the
labels read around the boundary follow $L_n$. This labeled
triangulated disk is a \emph{membrane}. Its labels specify positions
in the lattice; the numbers $X_q$ or $h(q)$ are separate data assigned
to those positions. The initial fan $\Sigma$, with each panel divided
into elementary triangles, is one example.

The general definition also allows triangulated disks and single
edges to be joined successively at single boundary vertices.
Distinct vertices may have
the same lattice label, so the resulting surface can overlap itself.
Its \emph{area} is the number of triangular faces, counting each face
separately even when images overlap. A membrane is \emph{minimal}
if it has the smallest possible area among all membranes with the
same boundary loop \cite[\S\S20--21]{LamPostnikov}. All allowed
triangles are congruent, so this also minimizes the sum of their
Euclidean areas. Minimality concerns the geometry of the surface,
independently of the values of $X_q$ or $h(q)$.

\smallskip
\noindent\textbf{Why the theorem applies to our fan.}
Two geometric conditions enter. First, write each step of a boundary
loop as $e_a-e_b$ and record the index $b$ of the coordinate that
decreases. The loop is called \emph{$j$-increasing} if, after choosing
its starting point, these recorded indices are in nondecreasing
order. For $L_n$ they are
\[
 \underbrace{0,\ldots,0}_{n},\quad
 \underbrace{1,\ldots,1}_{n},\quad\ldots,\quad
 \underbrace{k+1,\ldots,k+1}_{n}.
\]
Thus our boundary satisfies this condition.

Second, the initial membrane must be minimal. To see this, let
$u_0,\ldots,u_{k+1}$ be the clockwise vertices of a regular polygon
centered at the origin in the plane, and use the linear map
\[
 \pi(q)=\sum_{i=0}^{k+1}q_i u_i.
\]
This realizes the \emph{Coxeter-plane projection} used by
Lam--Postnikov, up to the choice of planar coordinates and scale.
It sends panel $P_t$ to the triangle with vertices
$nu_0,nu_t,nu_{t+1}$. These triangles tile the polygon with vertices
$nu_0,\ldots,nu_{k+1}$ without overlapping interiors. Consequently
the fan projects one-to-one onto that polygon. Such a membrane,
with this boundary orientation, is called \emph{semisimple}.
For our boundary, Lam--Postnikov's Theorem~27.4 says that a membrane
is minimal precisely when it is semisimple. In particular, our fan
is minimal \cite[\S25 and Theorem~27.4]{LamPostnikov}.

\smallskip
\noindent\textbf{Which lattice points can be reached?}
Different minimal membranes spanning the same loop can contain
different interior lattice points. Their \emph{cloud} is the set of
all points appearing on at least one of these membranes:
\[
 \operatorname{cloud}(L_n)
 =\bigcup_{\substack{M\text{ minimal}\\\partial M=L_n}}
       \{\text{lattice labels of vertices of }M\}.
\]
For our loop, Lemma~\ref{lem:fan-cloud} in
Appendix~\ref{app:fan-cloud} proves
$\operatorname{cloud}(L_n)=\Delta_{k+1}(n)$ by constructing a minimal
membrane through any prescribed lattice point. Thus the cloud
includes every point where we seek to solve the recurrence.

\smallskip
\noindent\textbf{What the consistency theorem gives.}
Lam--Postnikov's Theorem~28.5 shows that minimal membranes with this
boundary can be connected by local changes. A \emph{tetrahedron move}
replaces two faces of an elementary tetrahedron by its other two
faces, retaining the same four lattice vertices and their assigned
values. An
\emph{octahedron move} replaces one patch by the opposite patch of
an elementary octahedron, exchanging one lattice vertex for another;
equation~\eqref{eq:positive-OR} computes the new value from the five
values already known. The theorem says that the resulting value
$X_q$ depends only on $q$ and the initial fan values, not on the
chosen sequence of changes \cite[Theorem~28.5]{LamPostnikov}.

More precisely, if $x_v$ denotes the initial variable at a fan
vertex $v$, then each $X_q$ has a \emph{positive Laurent expansion}
\[
 X_q=\sum_{\nu\in E_q}c_\nu\prod_{v\in\Sigma}x_v^{\nu_v},
 \qquad c_\nu\in\Z_{>0},\quad \nu_v\in\Z,
\]
where $E_q$ is a finite set of exponent vectors. ``Laurent'' means
that negative powers are permitted; ``positive'' means that all
coefficients are positive. Hence arbitrary positive numbers can be
substituted for the initial variables.

For real initial heights, substitute
$x_v=\exp(h(v)/\varepsilon)$ and let $\varepsilon\downarrow0$.
Taking $\varepsilon\log$ converts products to sums and a finite
positive sum to the maximum of its exponents:
\[
 h(q)=\lim_{\varepsilon\downarrow0}\varepsilon\log
       X_q\bigl((e^{h(v)/\varepsilon})_{v\in\Sigma}\bigr)
     =\max_{\nu\in E_q}\sum_{v\in\Sigma}\nu_vh(v).
\]
This operation is \emph{tropicalization}; it converts
\eqref{eq:positive-OR} into \eqref{eq:tropical-OR}. We therefore
obtain a consistent extension of arbitrary real fan data to the
entire simplex. It is unique because every point occurs on a
membrane reachable from the initial fan, and every local update is
determined by the values already present.

Our determinant construction gives a self-contained proof of this
extension and identifies the explicit paths and matchings that
compute it. In particular, it supplies the matching domain, local
weights, seam terms, and boundary normalization in our formula.

\begin{figure}[!htbp]\centering
\includegraphics[width=\textwidth]{assets/four-panel-general-kinks.pdf}
\caption{Four panels, $n=12$, and $p=(0,2,2,3,2,3)$. The retained
domain has two $300^\circ$ notches, in panels $023$ and $034$.
The displayed matching is a maximizing matching for one GUE input.
The values at $B,C$ supply the half-cap term; the three shortened
seams carry the assigned singleton weights. This example illustrates
Theorem~\ref{thm:general-k}; the proof is deterministic.}
\label{fig:four-panel-example}
\end{figure}
\FloatBarrier

\subsection{Panel coordinates and the retained cells}
Use coordinates
\[
 [i,j]_t=(n-j)e_0+(j-i)e_t+ie_{t+1},\qquad
 H_t(i,j)=h([i,j]_t),\qquad 0\le i\le j\le n.
\]
The black and white elementary triangles are respectively
\begin{align*}
 U^t_{i,j}&=\{[i,j]_t,[i,j+1]_t,[i+1,j+1]_t\},
       &&0\le i\le j<n,\\
 D^t_{i,j}&=\{[i,j]_t,[i+1,j]_t,[i+1,j+1]_t\},
       &&0\le i<j<n.
\end{align*}
Fix the target
\begin{equation}
 p=(0,\alpha_1,\ldots,\alpha_{k+1}),\qquad
 \alpha_t\in\Z_{>0},\qquad \sum_{t=1}^{k+1}\alpha_t=n.
 \label{eq:target}
\end{equation}
In particular $n\ge k+1$. Retain elementary triangles in the regions
\begin{equation}
 \begin{aligned}
 R_1(p)&=\{q\in P_1:q_1\le\alpha_1,\ q_2\ge\alpha_2\},\\
 R_t(p)&=\{q\in P_t:q_t\ge\alpha_t\ \text{or}\
                  q_{t+1}\ge\alpha_{t+1}\},&&2\le t\le k-1,\\
 R_k(p)&=\{q\in P_k:q_k\ge\alpha_k,\ q_{k+1}\le\alpha_{k+1}\}.
 \end{aligned}
 \label{eq:general-k-domain}
\end{equation}
At a middle-panel notch, a triangle $T$ is retained precisely when
\[
 \min_{v\in T}q_t(v)\ge\alpha_t
 \quad\text{or}\quad
 \min_{v\in T}q_{t+1}(v)\ge\alpha_{t+1}.
\]
This is containment of the whole triangle in one of the two
half-planes. It is stronger than asking each vertex to satisfy one
inequality or the other. For example, in a middle panel put
$a=\alpha_t$, $b=\alpha_{t+1}$. The triangle
$D^t_{b-1,a+b-1}$ has $(q_t,q_{t+1})$-coordinates
$(a,b-1),(a-1,b),(a,b)$. Each vertex passes the vertexwise test,
but an interior point of the edge joining the first two does not.
This triangle must be removed.

For use in the proof, the exact integer rules are listed below. Put
$\delta=j-i$; the usual ranges defining $U$ and $D$ are understood.
\begin{equation}
\begin{array}{c|c|c}
 &U^t_{i,j}\text{ retained}&D^t_{i,j}\text{ retained}\\\hline
 t=1&i\ge\alpha_2,\ \delta<\alpha_1&
       i\ge\alpha_2,\ \delta\le\alpha_1\\
 1<t<k&\delta\ge\alpha_t\ \text{or}\ i\ge\alpha_{t+1}&
       \delta\ge\alpha_t+1\ \text{or}\ i\ge\alpha_{t+1}\\
 t=k&i<\alpha_{k+1},\ \delta\ge\alpha_k&
       i<\alpha_{k+1},\ \delta\ge\alpha_k+1
\end{array}
\label{eq:cell-rules}
\end{equation}
These follow by taking the minimum or maximum of the relevant
coordinate on the three vertices of a triangle. The one-unit shifts
between the $U$ and $D$ rules record their different positions along
the notch boundary. Write $\cA_p$ for the retained triangular complex.

\subsection{The graph and its seam assignments}
Place a dual vertex in every retained triangle, with its triangle's
color, and join opposite-colored vertices across each shared
within-panel side. Along seam $0(t+1)$, identify the facing black
vertices $U^t_{j,j}$ and $U^{t+1}_{0,j}$ whenever both survive. They
survive for $j=\alpha_{t+1},\ldots,n-1$. The resulting bipartite graph
is $G_p$.

\Needspace{8\baselineskip}
It is often easier to work before making the identification. Keep the
two facing black vertices and add a white vertex joined to both:
\begin{center}
\begin{tikzpicture}[baseline=(current bounding box.center),scale=0.85]
\node[circle,fill=black,inner sep=2.5pt,label=below:{$b_-$}] (l) at (0,0) {};
\node[circle,draw,fill=white,inner sep=2.5pt,label=above:{$w$}] (w) at (1.2,0) {};
\node[circle,fill=black,inner sep=2.5pt,label=below:{$b_+$}] (r) at (2.4,0) {};
\draw (l)--(w)--(r);
\node at (4.4,0) {$\longleftrightarrow$};
\node[circle,fill=black,inner sep=3pt,label=below:{$b_-=b_+$}] at (6.3,0) {};
\node at (1.2,-0.85) {split seam};
\node at (6.3,-0.85) {merged seam};
\end{tikzpicture}
\end{center}
In a perfect matching of the split graph, $w$ matches exactly one of
$b_-,b_+$. That black triangle becomes a \emph{singleton}; the other
black triangle matches to an ordinary white triangle within its panel.
After merging the black vertices, only this ordinary matching edge
remains. Conversely, an ordinary edge at the merged vertex determines
its panel and therefore determines which black triangle must match to
$w$. This proves a bijection of matching sets.

We define $\cT_p$ using the split graph: its configurations are ordinary
lozenges together with one assigned singleton for each retained seam
segment. Thus the location of every seam singleton is part of a legal
tiling. We use $\cM(G_p)$ for the corresponding merged matchings.
In the raw positive model introduced below, the two connector edges
have weight one, so the same bijection preserves raw weights. The
symmetric singleton scores are a later change of weights.
Strict positivity in \eqref{eq:target} removes the common apex from
the retained complex, so it creates no additional seam identification.

A retained seam segment has upper endpoint
$(n-j)e_0+je_{t+1}$ with
\begin{equation}
                   j=\alpha_{t+1}+1,\ldots,n.
 \label{eq:retained-segments}
\end{equation}
Its two facing triangles are $U^t_{j-1,j-1}$ and
$U^{t+1}_{0,j-1}$. This explains the shift by one between a connector's
index and its segment's upper-endpoint index.

\subsection{Symmetric weights}
The red lozenges are $U^t_{i,j}\cup D^t_{i,j+1}$. The other two
orientations are called blue and green; their names may exchange under
reflection of a panel, without changing their weights. For a lozenge
$\ell$ with acute vertices $a_1,a_2$ and obtuse vertices $o_1,o_2$, set
\begin{equation}
 w_h(\ell)=
 \begin{cases}
 0,&\ell\text{ red},\\
 \dfrac12\bigl[h(a_1)+h(a_2)-h(o_1)-h(o_2)\bigr],
                         &\ell\text{ blue or green}.
 \end{cases}
 \label{eq:bulk}
\end{equation}
Equivalently the nonred weight is $\frac32\omega_h(\ell)$, where
$\omega_h$ is the bracket in \eqref{eq:bulk} divided by three.
The singleton weights on seam $0(t+1)$ are
\begin{equation}
 \vartheta^-_{t,j}=\frac{H_t(j-1,j)-H_t(j,j)}2,
 \qquad
 \vartheta^+_{t,j}=\frac{H_{t+1}(1,j)-H_{t+1}(0,j)}2.
 \label{eq:seam}
\end{equation}
The minus sign labels a singleton in panel $t$ and the plus sign one
in panel $t+1$. These are labels, not a choice of an extra algebraic sign.
Define
\begin{equation}
 W_p^{\rf}(M;h)=\sum_{\ell\in M}w_h(\ell)
 +\sum_{t=1}^{k-1}\sum_{j=\alpha_{t+1}+1}^n
                   \vartheta^{\epsilon_{t,j}(M)}_{t,j}.
 \label{eq:general-k-score}
\end{equation}

\Needspace{16\baselineskip}
\begin{theorem}[Multidimensional fan identity]\label{thm:general-k}
For every $k\ge2$, every target \eqref{eq:target}, and every compatible
real input on $\Sigma$, let $h$ be its unique tropical multidimensional
octahedron-recurrence extension. Then $G_p$ has a perfect matching and
\begin{equation}
 \boxed{h(p)=\frac12\bigl[h(B_p)+h(C_p)\bigr]
                 +\max_{M\in\cT_p}W_p^{\rf}(M;h),}
 \label{eq:general-k-identity}
\end{equation}
where
\begin{equation}
 B_p=\alpha_1e_1+(n-\alpha_1)e_2,\qquad
 C_p=(n-\alpha_{k+1})e_k+\alpha_{k+1}e_{k+1}.
 \label{eq:general-k-caps}
\end{equation}
No hive inequalities are assumed. There is no additional scalar
correction at a middle-panel notch.
\end{theorem}

As explained in Remark~\ref{rem:prior-work}, DKK's construction
already supplies general fan flow formulas. The content of this
identity is the explicit tiling family $\mathcal T_p$, the local score
$W_p^{\rf}$, and the displayed boundary normalization.
All quantities on the right side are read directly from the initial
fan: the target specifies the domain, the input heights specify the
local scores, and $B_p,C_p$ specify the two cap values. The maximum is
attained because the graph is finite; nonemptiness is part of the
conclusion, not an assumption of the proof.

There are $k-2$ notches, at
\[
 K_t=(n-\alpha_t-\alpha_{t+1})e_0+
           \alpha_te_t+\alpha_{t+1}e_{t+1},\qquad 2\le t\le k-1.
\]
An equilateral development of a long fan can overlap. Such crossings
have no role in the abstract graph or in the proof.

\begin{corollary}[A positive apex coordinate]\label{cor:translated}
Let $s\in\Z_{\ge0}$ and $\alpha_t\in\Z_{>0}$ satisfy
$s+\sum_{t=1}^{k+1}\alpha_t=n$, so
$p'=(s,\alpha_1,\ldots,\alpha_{k+1})\in\Delta_{k+1}(n)$.
Restrict the fan to $q_0\ge s$ and translate it by $-se_0$.
Apply the theorem at size $n'=n-s$ and translate the resulting
domain and cap points back by $se_0$. This gives the same matching
formula for $h(p')$.
\end{corollary}
\begin{proof}
Translation preserves every octahedron contained in the restricted
simplex and every local weight. Its initial faces are precisely the
restricted panels. Uniqueness of the recurrence extension then identifies
the value at the translated target.
\end{proof}
Targets with some $\alpha_t=0$ require additional boundary rules and are
outside this theorem.

\subsection{The smallest tetrahedral example}
Take $k=2$, $n=3$, and $p=(0,1,1,1)$. The initial surface has two
panels, so one octahedron update already determines $h(p)$.
Write
\[
 A=H_1(1,2),\quad D=H_2(1,2),\quad
 B=H_1(2,3),\quad C=H_2(1,3),\quad
 S=H_1(2,2)=H_2(0,2).
\]
The recurrence says
\begin{equation}
                h(p)=\max\{A+C,D+B\}-S.
 \label{eq:small-example}
\end{equation}
The retained split graph is an eight-cycle and has two perfect
matchings. Figure~\ref{fig:small-tetrahedral-example} shows the domain
and both legal tilings. Directly summing their local scores gives
\[
 W_1=A-S+\tfrac12(C-B),\qquad
 W_2=D-S+\tfrac12(B-C).
\]
\begin{figure}[htbp]
\centering
\resizebox{\textwidth}{!}{
\begin{tikzpicture}[x=1cm,y=1cm,line join=round,line cap=round,
  every node/.style={font=\small},
  tile/.style={draw=white,line width=0.65pt},
  seam/.style={draw=violet!75!black,dashed,line width=0.85pt},
  boundary/.style={draw=black!70,line width=0.8pt},
  height/.style={font=\small,fill=white,inner sep=1pt},
  capheight/.style={height,text=blue!55!black,font=\small\bfseries}]
\begin{scope}[shift={(0,0.5)},scale=1]
\filldraw[fill=black!2,draw=black!25,line width=0.5pt] (-0.0000000,-2.0000000)--(-2.5980762,-0.5000000)--(-0.0000000,1.0000000)--cycle;
\draw[black!12,line width=0.3pt] (-0.0000000,-2.0000000)--(-0.8660254,-1.5000000)--(-0.0000000,-1.0000000)--cycle;
\draw[black!12,line width=0.3pt] (-0.8660254,-1.5000000)--(-1.7320508,-1.0000000)--(-0.8660254,-0.5000000)--cycle;
\draw[black!12,line width=0.3pt] (-0.8660254,-1.5000000)--(-0.0000000,-1.0000000)--(-0.8660254,-0.5000000)--cycle;
\draw[black!12,line width=0.3pt] (-0.0000000,-1.0000000)--(-0.8660254,-0.5000000)--(-0.0000000,0.0000000)--cycle;
\draw[black!12,line width=0.3pt] (-1.7320508,-1.0000000)--(-2.5980762,-0.5000000)--(-1.7320508,0.0000000)--cycle;
\draw[black!12,line width=0.3pt] (-1.7320508,-1.0000000)--(-0.8660254,-0.5000000)--(-1.7320508,0.0000000)--cycle;
\draw[black!12,line width=0.3pt] (-0.8660254,-0.5000000)--(-1.7320508,0.0000000)--(-0.8660254,0.5000000)--cycle;
\draw[black!12,line width=0.3pt] (-0.8660254,-0.5000000)--(-0.0000000,0.0000000)--(-0.8660254,0.5000000)--cycle;
\draw[black!12,line width=0.3pt] (-0.0000000,0.0000000)--(-0.8660254,0.5000000)--(-0.0000000,1.0000000)--cycle;
\filldraw[fill=black!2,draw=black!25,line width=0.5pt] (0.0000000,-2.0000000)--(0.0000000,1.0000000)--(2.5980762,-0.5000000)--cycle;
\draw[black!12,line width=0.3pt] (0.0000000,-2.0000000)--(0.0000000,-1.0000000)--(0.8660254,-1.5000000)--cycle;
\draw[black!12,line width=0.3pt] (0.0000000,-1.0000000)--(0.0000000,0.0000000)--(0.8660254,-0.5000000)--cycle;
\draw[black!12,line width=0.3pt] (0.0000000,-1.0000000)--(0.8660254,-1.5000000)--(0.8660254,-0.5000000)--cycle;
\draw[black!12,line width=0.3pt] (0.8660254,-1.5000000)--(0.8660254,-0.5000000)--(1.7320508,-1.0000000)--cycle;
\draw[black!12,line width=0.3pt] (0.0000000,0.0000000)--(0.0000000,1.0000000)--(0.8660254,0.5000000)--cycle;
\draw[black!12,line width=0.3pt] (0.0000000,0.0000000)--(0.8660254,-0.5000000)--(0.8660254,0.5000000)--cycle;
\draw[black!12,line width=0.3pt] (0.8660254,-0.5000000)--(0.8660254,0.5000000)--(1.7320508,0.0000000)--cycle;
\draw[black!12,line width=0.3pt] (0.8660254,-0.5000000)--(1.7320508,-1.0000000)--(1.7320508,0.0000000)--cycle;
\draw[black!12,line width=0.3pt] (1.7320508,-1.0000000)--(1.7320508,0.0000000)--(2.5980762,-0.5000000)--cycle;
\filldraw[fill=blue!13,draw=black!30,line width=0.4pt] (-0.0000000,-1.0000000)--(-0.8660254,-0.5000000)--(-0.0000000,0.0000000)--cycle;
\filldraw[fill=blue!13,draw=black!30,line width=0.4pt] (-0.8660254,-0.5000000)--(-0.0000000,0.0000000)--(-0.8660254,0.5000000)--cycle;
\filldraw[fill=blue!13,draw=black!30,line width=0.4pt] (-0.0000000,0.0000000)--(-0.8660254,0.5000000)--(-0.0000000,1.0000000)--cycle;
\filldraw[fill=green!12!white,draw=black!30,line width=0.4pt] (0.0000000,-1.0000000)--(0.0000000,0.0000000)--(0.8660254,-0.5000000)--cycle;
\filldraw[fill=green!12!white,draw=black!30,line width=0.4pt] (0.0000000,0.0000000)--(0.8660254,-0.5000000)--(0.8660254,0.5000000)--cycle;
\filldraw[fill=green!12!white,draw=black!30,line width=0.4pt] (0.0000000,0.0000000)--(0.0000000,1.0000000)--(0.8660254,0.5000000)--cycle;
\node[font=\footnotesize,text=black!50] at (-1.55,-0.95) {$012$};
\node[font=\footnotesize,text=black!50] at (1.55,-0.95) {$023$};
\node[font=\footnotesize,text=black!60,below=3pt] at (0,-2) {$0$};
\node[font=\footnotesize,text=black!60,left=3pt] at (-2.5980762,-0.5000000) {$1$};
\node[font=\footnotesize,text=black!60,right=3pt] at (2.5980762,-0.5000000) {$3$};
\draw[boundary] (-0.0000000,-1.0000000)--(-0.8660254,-0.5000000)--(-0.8660254,0.5000000)--(-0.0000000,1.0000000)--(0.8660254,0.5000000)--(0.8660254,-0.5000000)--cycle;
\draw[seam] (-0.0000000,-1.0000000)--(-0.0000000,1.0000000);
\fill[black] (-0.8660254,-0.5000000) circle[radius=0.7pt];
\node[height,anchor=east] at (-0.9360254,-0.5200000) {$A$};
\fill[blue!55!black] (-0.8660254,0.5000000) circle[radius=0.7pt];
\node[capheight,anchor=east] at (-0.9360254,0.5200000) {$B$};
\fill[blue!55!black] (0.8660254,0.5000000) circle[radius=0.7pt];
\node[capheight,anchor=west] at (0.9360254,0.5200000) {$C$};
\fill[black] (0.8660254,-0.5000000) circle[radius=0.7pt];
\node[height,anchor=west] at (0.9360254,-0.5200000) {$D$};
\fill[black] (-0.0000000,0.0000000) circle[radius=0.7pt];
\node[height,anchor=west] at (0.0700000,0.0000000) {$S$};
\node[font=\footnotesize,text=black!60,above=3pt] at (0,1) {$2$};
\end{scope}
\begin{scope}[shift={(5.6,0)},scale=1.4]
\filldraw[tile,fill=blue!65] (-0.8660254,-0.5000000)--(-0.0000000,0.0000000)--(-0.0000000,1.0000000)--(-0.8660254,0.5000000)--cycle;
\filldraw[tile,fill=red!65] (-0.0000000,-1.0000000)--(-0.0000000,0.0000000)--(0.8660254,0.5000000)--(0.8660254,-0.5000000)--cycle;
\filldraw[tile,fill=yellow!65!orange] (-0.0000000,-1.0000000)--(-0.8660254,-0.5000000)--(-0.0000000,0.0000000)--cycle;
\filldraw[tile,fill=violet!38] (0.0000000,0.0000000)--(0.0000000,1.0000000)--(0.8660254,0.5000000)--cycle;
\draw[boundary] (-0.0000000,-1.0000000)--(-0.8660254,-0.5000000)--(-0.8660254,0.5000000)--(-0.0000000,1.0000000)--(0.8660254,0.5000000)--(0.8660254,-0.5000000)--cycle;
\draw[seam] (-0.0000000,-1.0000000)--(-0.0000000,1.0000000);
\fill[black] (-0.8660254,-0.5000000) circle[radius=0.7pt];
\node[height,anchor=east] at (-0.9360254,-0.5200000) {$A$};
\fill[blue!55!black] (-0.8660254,0.5000000) circle[radius=0.7pt];
\node[capheight,anchor=east] at (-0.9360254,0.5200000) {$B$};
\fill[blue!55!black] (0.8660254,0.5000000) circle[radius=0.7pt];
\node[capheight,anchor=west] at (0.9360254,0.5200000) {$C$};
\fill[black] (0.8660254,-0.5000000) circle[radius=0.7pt];
\node[height,anchor=west] at (0.9360254,-0.5200000) {$D$};
\fill[black] (-0.0000000,0.0000000) circle[radius=0.7pt];
\node[height,anchor=west] at (0.0700000,0.0000000) {$S$};
\node[font=\footnotesize,text=black!60,above=3pt] at (0,1) {$2$};
\end{scope}
\begin{scope}[shift={(10.7,0)},scale=1.4]
\filldraw[tile,fill=red!65] (-0.0000000,-1.0000000)--(-0.8660254,-0.5000000)--(-0.8660254,0.5000000)--(-0.0000000,0.0000000)--cycle;
\filldraw[tile,fill=green!60!black] (-0.0000000,0.0000000)--(-0.0000000,1.0000000)--(0.8660254,0.5000000)--(0.8660254,-0.5000000)--cycle;
\filldraw[tile,fill=violet!38] (0.0000000,-1.0000000)--(0.0000000,0.0000000)--(0.8660254,-0.5000000)--cycle;
\filldraw[tile,fill=yellow!65!orange] (-0.0000000,0.0000000)--(-0.8660254,0.5000000)--(-0.0000000,1.0000000)--cycle;
\draw[boundary] (-0.0000000,-1.0000000)--(-0.8660254,-0.5000000)--(-0.8660254,0.5000000)--(-0.0000000,1.0000000)--(0.8660254,0.5000000)--(0.8660254,-0.5000000)--cycle;
\draw[seam] (-0.0000000,-1.0000000)--(-0.0000000,1.0000000);
\fill[black] (-0.8660254,-0.5000000) circle[radius=0.7pt];
\node[height,anchor=east] at (-0.9360254,-0.5200000) {$A$};
\fill[blue!55!black] (-0.8660254,0.5000000) circle[radius=0.7pt];
\node[capheight,anchor=east] at (-0.9360254,0.5200000) {$B$};
\fill[blue!55!black] (0.8660254,0.5000000) circle[radius=0.7pt];
\node[capheight,anchor=west] at (0.9360254,0.5200000) {$C$};
\fill[black] (0.8660254,-0.5000000) circle[radius=0.7pt];
\node[height,anchor=west] at (0.9360254,-0.5200000) {$D$};
\fill[black] (-0.0000000,0.0000000) circle[radius=0.7pt];
\node[height,anchor=west] at (0.0700000,0.0000000) {$S$};
\node[font=\footnotesize,text=black!60,above=3pt] at (0,1) {$2$};
\end{scope}
\node[font=\small\bfseries] at (0,2.18) {(a) Retained domain};
\node[font=\small\bfseries] at (5.6,2.18) {(b) Tiling $M_1$};
\node[font=\small\bfseries] at (10.7,2.18) {(c) Tiling $M_2$};
\node[font=\footnotesize] at (0,-2.04) {Six triangles; seam $02$ dashed};
\node[font=\small] at (0,-2.61) {Half-cap term: $\frac12(B+C)$};
\node[font=\small] at (5.6,-2.04) {$W_1=A-S+\frac12(C-B)$};
\node[font=\small] at (10.7,-2.04) {$W_2=D-S+\frac12(B-C)$};
\node[font=\small] at (5.6,-2.61) {$\frac12(B+C)+W_1=A+C-S$};
\node[font=\small] at (10.7,-2.61) {$\frac12(B+C)+W_2=D+B-S$};
\end{tikzpicture}}
\caption{The smallest tetrahedral example: $k=2$, $n=3$, and
$p=(0,1,1,1)$. The left view shows the six retained triangles on panels
$012$ and $023$; the other views show its two legal tilings at a larger
scale. Red lozenges have score zero; blue and green lozenges have the
nonred score. Gold and purple triangles are the assigned singletons
in the left and right panels, respectively. The dashed line marks seam
$02$. Adding the half-cap term to the displayed scores gives precisely
the two alternatives in \eqref{eq:small-example}.}
\label{fig:small-tetrahedral-example}
\end{figure}
\FloatBarrier

Adding the cap term $\tfrac12(B+C)$ gives the two alternatives in
\eqref{eq:small-example}. This is the general theorem in its smallest
case: the matching choice supplies the maximum, while the cap and seam
terms supply its normalization. With more panels, the same mechanism
persists but many intermediate seam states are possible.

\section{The proof in one identity}\label{sec:roadmap}
The central calculation is more transparent before tropicalization.
Replace the real input heights by independent compatible variables
$x_v>0$. On an ordinary dual edge crossing the primal side $[v,w]$,
put the \emph{raw} weight
\[
                            r(v,w)=(x_vx_w)^{-1};
\]
give connector edges weight one. Let $Z_p(x)$ be the sum of the products
of these weights over all perfect matchings of the retained split
graph. A partition function here is just this finite weighted sum.
Let $X_p(x)$ be the positive recurrence value.

We will prove
\begin{equation}
                        X_p(x)=\mathcal N_p(x)Z_p(x),
 \label{eq:positive-main}
\end{equation}
with a completely explicit factor $\mathcal N_p$. There are three
expressions for the same quantity:
\[
 \underbrace{X_p}_{\text{recurrence}}
 =Q_1(n)\mathcal E_p\,
    \underbrace{L_p}_{\text{disjoint paths}},\qquad
 \underbrace{Z_p}_{\text{retained matchings}}
 =\frac{\mathcal P}{\mathcal F}\,L_p,
 \qquad
 \mathcal N_p\frac{\mathcal P}{\mathcal F}=Q_1(n)\mathcal E_p.
\]
Here $\mathcal P$ is a reference-matching product, $\mathcal F$ is the
product of forced edges removed from a larger graph, and
$\mathcal E_p$ comes from diagonal changes of basis in the path
matrices. Each factor will be defined where it first enters the proof.
The last equality is a boundary cancellation, verified independently
of the recurrence.

Finally put $x_v=\exp(h(v)/\varepsilon)$. The logarithm of a matching
product is its raw score divided by $\varepsilon$. As
$\varepsilon\downarrow0$, $\varepsilon\log Z_p$ tends to the maximum
raw score. The logarithm of $\mathcal N_p$ changes that raw score into
the symmetric rhombus and seam score and leaves exactly the half-cap
term. This is why the positive identity proves
Theorem~\ref{thm:general-k}.

\paragraph{Conventions.}
For matrix indices, $[a:b]$ means the integers from $a$ to $b$ in
increasing order. An empty determinant and an empty product are both
one. Panel matrix indices are $1,\ldots,n$; geometric port indices
are $0,\ldots,n-1$, so port $j$ corresponds to matrix index $j+1$.
All determinants below have their row and column sets in the stated
order. This convention is necessary for the signs.

\section{One panel becomes a triangular path network}\label{sec:network}
This section has one goal: to construct a matrix whose consecutive
minors reproduce the data on a single panel. We do so directly from
paths, so there is no need to reconstruct a matrix from prescribed
minors.

Use positive compatible input variables and write
\[
 x_t(i,j)=x_{[i,j]_t},\qquad
 Q_t(j)=x_t(0,j),\qquad Q_{t+1}(j)=x_t(j,j).
\]
The last two expressions describe the two radial sides of panel $t$.
On a shared side, compatibility makes the definitions from adjacent
panels agree.

\subsection{The network and the reference matching}
In a full panel, pair $U^t_{i,j}$ with $D^t_{i,j}$ for $0\le i<j<n$.
These reference edges cover every white triangle. An alternating path
can replace a reference edge by one of the other edges at its white
triangle. Divide the new raw weight by the reference weight, and
contract the reference edges. This gives a directed triangular network
with vertices $(i,j)$, $0\le i\le j<n$, and arcs
\begin{align}
 (i,j)&\longrightarrow(i+1,j),
 &\text{weight }&\frac{x_t(i,j)}{x_t(i+1,j)},\notag\\
 (i,j)&\longrightarrow(i,j-1),
 &\text{weight }&\frac{x_t(i+1,j+1)}{x_t(i+1,j)}.
 \label{eq:networkarcs}
\end{align}
Only arcs whose endpoints lie in the indicated triangle are present.
Both types lower $j-i$ by one, so the network is acyclic.
The incoming ports are $L_j=(0,j)$ and the outgoing ports are
$R_j=(j,j)$, for $0\le j<n$. Within a panel $L_0=R_0$ and its
length-zero path has weight one.

Let $T_t$ be the path matrix:
\[
 (T_t)_{i+1,j+1}=\sum_{\gamma:L_j\to R_i}\operatorname{wt}(\gamma),
 \qquad \operatorname{wt}(\gamma)=\prod_{e\in\gamma}\operatorname{wt}(e).
\]
A path from $L_j$ cannot reach $R_i$ when $i>j$, so $T_t$ is upper
triangular. For example, when $n=3$ and all variables are one,
\[
                   T_t=\begin{pmatrix}1&1&1\\0&1&2\\0&0&1\end{pmatrix}.
\]
More generally its entries in that case are $\binom ji$: a path has
$j$ steps, of which exactly $i$ increase its first coordinate.

\subsection{Why determinants count disjoint paths}
We use the following finite version of the determinant path lemma.
\begin{lemma}[Determinant path cancellation]\label{lem:paths}
In a finite directed acyclic weighted graph, choose distinct starting
vertices and distinct terminal vertices, with an order on each list.
The determinant of their path matrix is the signed sum of weights of
vertex-disjoint path families using all these endpoints. A family is
signed by its permutation of the endpoint lists.
\end{lemma}
\begin{proof}
Expand the determinant, and then expand every path-matrix entry as a
sum over paths. Its terms are path families with the sign of their
endpoint permutation. For an intersecting family, choose the first
shared vertex in a fixed topological order, and the two least source
labels of paths sharing that vertex. Exchange the two tails from
that vertex onward. Acyclicity ensures the exchanged walks are still
paths. The prefixes at the chosen vertex do not change, so the same
rule selects the same pair again. This is an involution. It preserves
the product of edge weights and transposes two endpoints, reversing
the sign. All intersecting families therefore cancel.
\end{proof}
A selected terminal need not be a sink of the entire graph. It may
have outgoing arcs. In a disjoint family using every selected
terminal, no other path can pass through it, because the path ending
there already occupies that vertex. This observation will matter at
intermediate panel exits.

For our triangular network the surviving signs are positive.
Indeed, let $\delta=j-i$. A path starting at $L_J$ visits each level
$\delta=J,J-1,\ldots,0$ once. Write its vertex at level $\delta$ as
$(u(\delta),u(\delta)+\delta)$. At each step $u$ stays fixed or rises
by one. For disjoint paths starting at $L_J,L_K$ with $J<K$, the
second path has $u>0$ when it reaches level $J$, while the first has
$u=0$. Their strict order persists: integer-valued one-step changes
cannot reverse it without equality at some vertex. In particular,
their sink indices have the same strict order as their source indices.
Thus every square minor of $T_t$, with increasing row and column
sets, is an unsigned sum of disjoint families.

\paragraph{A two-panel illustration.}
Take $n=5$ and $p=(0,2,1,2)$ on the fan with panels $012$ and
$023$, and set all initial variables equal to one. Thus every
network arc has weight one. Join $R_j^{(1)}$ to $L_j^{(2)}$ by a
directed edge of weight one, keeping the two port vertices distinct.
The source and exit lists for this target are
\[
 (s_1,s_2,s_3)=(L_2^{(1)},L_3^{(1)},L_4^{(1)}),\qquad
 (t_1,t_2,t_3)=(R_0^{(1)},R_0^{(2)},R_1^{(2)}).
\]
The general correspondence is explained in Section~\ref{sec:states}
and \eqref{eq:gk-multi-exit-value}. With rows indexed by the exits
and columns by the sources, the path matrix is
\[
 H_{ab}=\sum_{\gamma:s_b\to t_a}\operatorname{wt}(\gamma),
 \qquad H=\begin{pmatrix}1&1&1\\4&8&16\\4&12&32\end{pmatrix},
 \qquad\det H=16.
\]
The determinant expansion has $368$ positive and $352$ negative
path families. Lemma~\ref{lem:paths} cancels the intersecting
families, leaving $16$ disjoint families.
Figure~\ref{fig:path-cancellation} overlays one of these families on
the full $5\times5$ rhombus, marks the retained Speyer hexagon,
and shows the corresponding tiling in a separate panel.
Here the hexagon has $24$ unit triangles. With the seam assignments
of Section~\ref{sec:setup}, every legal configuration consists of ten
ordinary lozenges and four seam singletons. There are $16$ such
configurations, in bijection with the disjoint path families.
This is the two-panel case of the matching formula~\cite{Speyer}.

\begin{figure}[!htbp]
\centering
\resizebox{0.98\textwidth}{!}{\input{assets/determinant-path-cancellation.tex}}
\caption{The paths and their corresponding tiling for $n=5$ and
$p=(0,2,1,2)$. In (a), the pale hexagon, bounded in purple, is the
retained region $R_1(p)\cup R_2(p)$ inside the $5\times5$ rhombus;
its six sides have length two. Each network vertex $(t,i,j)$ lies
at the edge midpoint $\tfrac12([i,j]_t+[i+1,j+1]_t)$; the three
colors distinguish the paths $s_r\to t_r$. Ordinary steps cross
their selected lozenges; a seam step crosses its assigned right
singleton. Dashed colored arrows encode forced pairs removed
during peeling; solid colored arrows encode retained matching
choices. Panel (b), at the same lattice scale and orientation, shows
the tiling obtained from these exact paths by restoring unused
reference edges and removing the forced pairs. Its ordinary
lozenges comprise four red, three blue, and three green tiles; these
colors specify lozenge type. Gold and purple triangles are the seam
singletons in panels $012$ and $023$, respectively. Their labels
$w_1,w_2,w_3,w_4$ identify the assigned connectors. The dashed
vertical lines mark seam $02$.}
\label{fig:path-cancellation}
\end{figure}
\FloatBarrier

\clearpage
\paragraph{One cancellation, shown explicitly.}
Figure~\ref{fig:tail-swap} illustrates the involution in
Lemma~\ref{lem:paths} on the same $5\times5$ rhombus. In its left
panel, the orange path goes from $s_1$ to $t_1$, the blue path
$\gamma_2$ from $s_2$ to $t_2$, and the teal path $\gamma_3$ from
$s_3$ to $t_3$. The blue and teal paths share exactly one network
vertex,
\[
 \mathsf z=(1,2,3),\qquad
 \operatorname{position}(\mathsf z)
   =\tfrac12\bigl([2,3]_1+[3,4]_1\bigr).
\]
Thus $\mathsf z$ is the first shared vertex in any topological order.
Write $\gamma_r=\gamma_r^-\cdot\gamma_r^+$, splitting at
$\mathsf z$, for $r=2,3$. Keep both prefixes and exchange the tails:
\[
 \gamma_2^*=\gamma_2^-\cdot\gamma_3^+,
 \qquad
 \gamma_3^*=\gamma_3^-\cdot\gamma_2^+.
\]
The right panel shows the result. Blue now ends at $t_3$ and teal
at $t_2$; orange is unchanged. This transposes two endpoints, changing
the determinant sign from $+$ to $-$. Every directed edge is used
with exactly the same multiplicity, so for arbitrary edge weights
\[
 \operatorname{wt}(\gamma_1)\operatorname{wt}(\gamma_2)
        \operatorname{wt}(\gamma_3)
 =\operatorname{wt}(\gamma_1)\operatorname{wt}(\gamma_2^*)
        \operatorname{wt}(\gamma_3^*).
\]
Their signed contributions therefore sum to zero (here, $+1-1=0$).
Swapping again recovers the original family.

\begin{figure}[!htbp]
\centering
\resizebox{0.98\textwidth}{!}{\input{assets/determinant-tail-swap.tex}}
\caption{A single path cancellation on the same two-panel fan.
The endpoints belong to the full panel networks, before forced-edge
peeling. The shaded hexagon marks the retained matching region; the
determinant paths run in the larger network.
All path vertices are lattice-edge midpoints. The circled vertex
$\mathsf z$ is the sole intersection of the blue and teal paths.
Path colors follow their sources, while terminal labels stay fixed:
only the colors of the two tails change between (a) and (b).
The two families have equal weight and opposite determinant signs.
Neither family represents a matching: the two outgoing choices at
$\mathsf z$ would use the same reference white triangle $D^1_{2,3}$
twice. The disjoint family and its valid tiling are shown separately
in Figure~\ref{fig:path-cancellation}.}
\label{fig:tail-swap}
\end{figure}
\FloatBarrier

\subsection{The chamber minors telescope}
Take sources $L_{j-i},\ldots,L_{j-1}$ and sinks
$R_0,\ldots,R_{i-1}$, where $1\le i\le j\le n$.
There is exactly one disjoint family. Put $d=j-i$ and label its paths
by $\ell=0,\ldots,i-1$. Path $\ell$ starts at $L_{d+\ell}$,
first increases its first coordinate to $\ell$, and then decreases
its second coordinate to $\ell$.

Here is why no other family is possible. At level $\delta$, path
$\ell$ cannot have first coordinate greater than
$\min(\ell,d+\ell-\delta)$: it ends at $R_\ell$ and has taken only
$d+\ell-\delta$ steps. The path with $\ell=0$ must stay at first
coordinate zero. Inductively, disjoint order requires path $\ell$ to
stay strictly above path $\ell-1$ on all their common levels.
The preceding upper bound is consequently attained at every level.
This forces the displayed bend-first path.

For $J=d+\ell$, its two straight portions have combined weight
\[
 \frac{x_t(0,J)}{x_t(\ell,J)}
 \frac{x_t(\ell+1,J+1)}{x_t(\ell+1,\ell+1)}.
\]
In the product over $\ell$, the diagonal chain telescopes:
\[
 \prod_{\ell=0}^{i-1}
 \frac{x_t(\ell+1,d+\ell+1)}{x_t(\ell,d+\ell)}
 =\frac{x_t(i,j)}{x_t(0,d)}.
\]
The remaining factors lie on radial sides. Lemma~\ref{lem:paths} now
 gives
\begin{equation}
 \det T_t[1:i,j-i+1:j]
 =\frac{x_t(i,j)\prod_{\ell=j-i+1}^{j-1}Q_t(\ell)}
        {\prod_{\ell=1}^{i}Q_{t+1}(\ell)}.
 \label{eq:Tchamber}
\end{equation}
For example, the minor of the displayed $3\times3$ matrix with sources
$\{1,2\}$ and sinks $\{0,1\}$ is $2-1=1$. Its entries count several
individual paths, but cancellation leaves the unique disjoint family.

The radial products disappear after a diagonal change of basis. Set
\[
 D_t=\operatorname{diag}(Q_t(1),\ldots,Q_t(n)),\qquad
 A_t=D_{t+1}T_tD_t^{-1}.
\]
Multiplying the selected rows and columns in \eqref{eq:Tchamber} gives
\begin{equation}
       \det A_t[1:i,j-i+1:j]=\frac{x_t(i,j)}{Q_t(j)}.
 \label{eq:Achamber}
\end{equation}
These consecutive minors are called \emph{chamber minors}. Their
meaning here is simply that the entire triangular input array is
encoded by explicit minors of the explicitly constructed matrix $A_t$.

\section{Gluing panels: keep the seam states}\label{sec:states}
To concatenate two networks, join $R_j$ of the earlier panel to $L_j$
of the next by a directed unit-weight edge. Ports belonging to different
panels remain distinct, including their index-zero ports. A path can
stop after any panel; an intermediate exit is a genuine endpoint at
that stage, rather than a later copy of a port with the same index.

This section uses port indices $0,\ldots,n-1$ for rows and columns
of $T_t$. Thus the entry $(i,j)$ here is the matrix entry $(i+1,j+1)$
of Section~\ref{sec:network}.

\subsection{The induction quantity}
Choose an initial source set $J\subseteq\{1,\ldots,n-1\}$, with
$N=|J|$, and nonnegative exit counts $\beta_1,\ldots,\beta_k$ with
sum $N$. The exits after panel $t$ are the prefix
\[
 E_t=\{0,\ldots,\beta_t-1\};\qquad
 E_t=\varnothing\text{ if }\beta_t=0.
\]
After $t$ panels, some paths have terminated and the others continue.
For each set $S$ of continuing ports, define $Z_t(S)$ to be the total
weight of disjoint families that start at all sources $J$, occupy
all prescribed exits through stage $t$, and continue at exactly $S$.
In particular,
\[
 S\cap E_t=\varnothing,\qquad
 |S|=N-\sum_{s=1}^t\beta_s.
\]
Put $Z_t(S)=0$ for other states, and initialize
$Z_0(I)=\mathbf1_{\{I=J\}}$.

\begin{lemma}[Boundary-state gluing]\label{lem:gk-gluing}
For each admissible state $S$,
\begin{equation}
 Z_t(S)=
 \sum_{\substack{I\subseteq\{0,\ldots,n-1\}\\
                  |I|=\beta_t+|S|}}
       Z_{t-1}(I)\det T_t[E_t\cup S,I].
 \label{eq:gk-state-recursion}
\end{equation}
All row and column sets are increasing. Every minor in this formula
is a nonnegative, unsigned path sum.
\end{lemma}
\begin{proof}
Cut a disjoint family at the interface before panel $t$. The occupied
ports there give a unique set $I$. The earlier part has weight counted
by $Z_{t-1}(I)$; the new part consists of disjoint paths from $I$ to
$E_t\cup S$. By Lemma~\ref{lem:paths} and the local ordering argument,
its partition function is the displayed minor. Conversely, glue any
two such pieces at their common port set $I$. Their vertex sets lie
in separate stages, so no new intersection is created, and their
weights multiply. Summing over $I$ proves the identity.
\end{proof}
The induction closes because it keeps \emph{every} possible $S$,
including nonconsecutive sets. A scalar smaller-fan formula would lose
this information.

For a concrete illustration, take two panels, $n=5$, $J=\{2,4\}$,
and $\beta_1=\beta_2=1$. If all first-panel arc weights are one, the
four possible continuing states after that panel have weights
\[
 Z_1(\{1\})=2,\quad Z_1(\{2\})=5,\quad
 Z_1(\{3\})=4,\quad Z_1(\{4\})=1.
\]
Indeed $Z_1(\{s\})=\binom4s-\binom2s$. If the next panel has path
weight $\tau_s$ from $L_s$ to $R_0$, the final answer is
$2\tau_1+5\tau_2+4\tau_3+\tau_4$. The scalar sum $12$ alone cannot
be used to compute it.

\subsection{A determinant for all exits at once}
There is also a single determinant for the same partition function.
The path sum from initial source $j$ to port $r$ after panel $t$ is
$(T_t\cdots T_1)_{r,j}$. Stack these rows for all selected exits,
ordered first by stage and then by port, and restrict the columns to
$J$. Call the resulting square matrix $\mathscr L$.
\begin{lemma}[Ordered exits]\label{lem:multi-exit}
The determinant $\det\mathscr L$ equals $Z_k(\varnothing)$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:paths} to the concatenated acyclic network.
It remains to check the endpoint signs. Label the initial paths by
increasing source index. Their order is preserved inside the first
panel. Because $E_1$ is a prefix, the paths terminating there must be
the first $\beta_1$ labels; all continuing paths have larger labels.
Remove the terminated labels and repeat in the next panel. At stage
$t$, the first $\beta_t$ remaining labels terminate in their port
order. Thus the endpoint permutation in the stacked order is the
identity, and every disjoint family has sign $+1$.

The transfer matrices retain outgoing arcs at intermediate exits.
This causes no unwanted terms: in a disjoint family, a selected exit
is occupied by the path ending there, so no other path can traverse it.
\end{proof}
We will use the gluing lemma as the explanation of induction in $k$,
and the ordered-exit determinant as its connection to the recurrence.
They compute the same path partition function.

\section{Flag determinants give the recurrence}\label{sec:flags}
The path construction supplies one upper-triangular matrix $A_t$ for
each panel. We now show that products of these matrices encode all
recurrence values. This is the algebraic reason that the disjoint-path
partition function computes the desired value.

Return to matrix indices $1,\ldots,n$. Define
\[
 C_1=I_n,\qquad C_t=A_{t-1}\cdots A_1\quad(2\le t\le k+1).
\]
For a lattice point $q$, put $j=n-q_0$ and define
\begin{equation}
 X_q=Q_1(j)\det
 \operatorname{stack}_{t=1}^{k+1} C_t[1:q_t,1:j].
 \label{eq:gk-flag-formula}
\end{equation}
The notation means: take the first $q_t$ rows of each frame $C_t$,
restrict them to the first $j$ columns, and stack the blocks in
increasing $t$. There are $\sum_{t\ge1}q_t=j$ rows, so the matrix is
square. A \emph{flag} here means the nested sequence of subspaces
spanned by the first one, two, and subsequent rows of a frame.
No background about flag varieties is needed for the proof.

\subsection{The formula recovers the input}
At the fan point $[i,j]_t$, the only nonempty row blocks are the first
$j-i$ rows of $C_t$ and the first $i$ rows of $C_{t+1}$.
Because $C_t$ is upper triangular and $C_{t+1}=A_tC_t$, their $j$-column
stack factors as
\[
 \begin{pmatrix}I_j[1:j-i,1:j]\\ A_t[1:i,1:j]\end{pmatrix}
              C_t[1:j,1:j].
\]
Expanding along the identity rows leaves the chamber minor
$\det A_t[1:i,j-i+1:j]$, with positive sign. Moreover,
\[
 \det C_t[1:j,1:j]
 =\prod_{s=1}^{t-1}\det A_s[1:j,1:j]
 =\prod_{s=1}^{t-1}\frac{Q_{s+1}(j)}{Q_s(j)}
 =\frac{Q_t(j)}{Q_1(j)}.
\]
Consequently \eqref{eq:Achamber} gives
\[
 X_{[i,j]_t}
 =Q_1(j)\frac{Q_t(j)}{Q_1(j)}\frac{x_t(i,j)}{Q_t(j)}
 =x_t(i,j).
\]
This computation includes $i=0$ and $i=j$ by the empty-minor
convention. At $j=0$ it simply says that the apex value is $Q_1(0)$.

\subsection{Why the octahedron identity holds, with these signs}
To put all the determinants in one dimension, add the frame
\[
 \text{row}_r(C_0)=(-1)^{n-r}e_{n-r+1}^{\mathsf T},
                         \qquad 1\le r\le n.
\]
The signs are chosen so that initial rows from $C_0$ remove final
columns without changing the resulting sign. More precisely, let
$\Delta_q$ be the $n\times n$ determinant obtained by stacking the
first $q_t$ rows of $C_t$, in order $t=0,\ldots,k+1$.
Put $u=q_0$ and $j=n-u$. Permuting the columns into the order
$n,n-1,\ldots,j+1,1,\ldots,j$ puts these rows over their diagonal
pivots. That permutation has $uj+\binom u2=un-u(u+1)/2$ inversions.
The product of the inserted row signs is also
$(-1)^{un-u(u+1)/2}$. The two signs cancel, so expansion leaves the
smaller determinant with positive sign. Therefore
\[
 X_q=Q_1(n-q_0)\Delta_q.
\]

Fix $\lambda$ of coordinate sum $n-2$ and $i<j<r<s$.
Take the first $\lambda_t$ rows of each frame as $n-2$ common rows.
The next rows of the four selected frames give four extra vectors
$u,v,w,z$. Modulo the common rows, the elementary two-dimensional
identity is
\[
                   [u,w][v,z]=[u,v][w,z]+[u,z][v,w],
\]
where $[\ ,\ ]$ is a $2\times2$ determinant. If the common rows are
dependent, each of the six $n\times n$ determinants is zero, and the
same identity still holds.

To recover the actual block order, move each extra row of frame $a$
past the common rows of frames $t>a$. Its sign is
$\epsilon_a=(-1)^{\sum_{t>a}\lambda_t}$. Each of the three products
uses the four extra rows once, so every product acquires the same
factor $\epsilon_i\epsilon_j\epsilon_r\epsilon_s$. We obtain
\begin{equation}
 \Delta_{\lambda+e_i+e_r}\Delta_{\lambda+e_j+e_s}
 =\Delta_{\lambda+e_i+e_j}\Delta_{\lambda+e_r+e_s}
  +\Delta_{\lambda+e_i+e_s}\Delta_{\lambda+e_j+e_r}.
 \label{eq:flag-plucker}
\end{equation}
This is the rank-two Pl\"ucker relation, with its signs established
by the displayed row order.

Multiplying by $Q_1(n-q_0)$ preserves the relation. If the quadruple
omits $0$, every product gets $Q_1(n-\lambda_0)^2$.
If it includes $0$, every product gets
$Q_1(n-\lambda_0-1)Q_1(n-\lambda_0)$.
Thus the values \eqref{eq:gk-flag-formula} satisfy \emph{every} ordered
positive octahedron relation, including those changing $q_0$.
We have not yet assumed that the determinants are positive.

\subsection{Positivity and uniqueness use a terminating induction}
The recurrence itself supplies an order in which all nonseed values
are determined. Among positive-support indices $1,\ldots,k+1$ at a
nonseed point $q$, let $u$ be the least and $v$ the greatest.
A point is on the fan precisely when this support has span at most
one (including empty support). Thus a nonseed point has $v-u\ge2$.
Set $\lambda=q-e_u-e_v$ and use the quadruple $(0,u,v-1,v)$.
Solving the corresponding relation gives
\begin{equation}
 X_q=
 \frac{X_{q-e_v+e_0}X_{q-e_u+e_{v-1}}
       +X_{q-e_u+e_0}X_{q-e_v+e_{v-1}}}
      {X_{q-e_u-e_v+e_0+e_{v-1}}}.
 \label{eq:determining-update}
\end{equation}
All five points on the right have nonnegative coordinates. Each has
either a smaller positive-support span, or the same span with smaller
endpoint mass $q_u+q_v$. Ordering points lexicographically by these
two nonnegative integers gives a terminating induction with fan sites
as its base. To check the decrease, the new non-apex support stays
inside $[u,v]$. If an endpoint disappears, the span decreases. If
both remain, the added coordinate $v-1$ is strictly between them,
while their combined mass has decreased.

Starting from positive fan data, \eqref{eq:determining-update}
constructs positive values and allows no choices. The determinants
have the same seed values and obey that equation. At each inductive
step their denominator has already been identified with a positive
constructed value, so the equation identifies the next determinant
as well. This proves positivity without assuming it, and shows that
the constructed values satisfy all the other octahedron relations
because the determinants do.

We have proved the following statement.
\begin{lemma}[Positive extension]\label{lem:flags}
Every compatible positive input on the fan has a unique positive
extension satisfying all relations \eqref{eq:positive-OR}. It is
given by \eqref{eq:gk-flag-formula}.
\end{lemma}
The same determining order will later prove uniqueness of the tropical
extension, replacing the numerator sum by a maximum after taking logs.
This is the direct construction discussed in Section~\ref{sec:setup};
the established membrane-consistency result of Lam--Postnikov supplies
the broader context.

\subsection{Extracting the target path partition function}
At $p=(0,\alpha_1,\ldots,\alpha_{k+1})$, the first block consists of
$\alpha_1$ identity rows. Expanding along them gives
\begin{equation}
 X_p=Q_1(n)\det
 \operatorname{stack}_{t=2}^{k+1}
                  C_t[1:\alpha_t,\alpha_1+1:n].
 \label{eq:gk-target-minor}
\end{equation}
Let $K_1=I_n$ and $K_t=T_{t-1}\cdots T_1$ for $t\ge2$.
The diagonal changes of basis telescope to
$C_t=D_tK_tD_1^{-1}$. Row $r$ of block $t$ contributes $Q_t(r)$,
and each retained column $j$ contributes $Q_1(j)^{-1}$. Taking these
factors out of the determinant yields
\begin{equation}
 X_p=Q_1(n)\mathcal E_pL_p,\qquad
 \mathcal E_p=
 \frac{\displaystyle\prod_{t=2}^{k+1}
                         \prod_{j=1}^{\alpha_t}Q_t(j)}
      {\displaystyle\prod_{j=\alpha_1+1}^{n}Q_1(j)},
 \label{eq:gk-diagonal-factor}
\end{equation}
where $L_p$ is the determinant in \eqref{eq:gk-target-minor} with
$C_t$ replaced by $K_t$.

This is exactly the determinant of Lemma~\ref{lem:multi-exit} for
\[
 J=\{\alpha_1,\ldots,n-1\},\qquad
 \beta_t=\alpha_{t+1}\quad(1\le t\le k).
\]
Rows from $K_{t+1}$ represent exits after panel $t$, and its first
$\alpha_{t+1}$ rows represent ports $0,\ldots,\alpha_{t+1}-1$.
The column set represents the initial ports $J$. Hence
\begin{equation}
                         L_p=Z_k(\varnothing).
 \label{eq:gk-multi-exit-value}
\end{equation}
This proves the first equality in the roadmap: the recurrence value
is the disjoint-path partition function times the explicit diagonal
factor. Its sign and normalization have both been fixed.

\section{From paths to the retained matching graph}\label{sec:peeling}
We now prove the second equality in the roadmap. First a larger
matching graph has partition function $\mathcal P L_p$.
Then forced edges peel away, leaving exactly the domain of the theorem.
Keeping these two operations separate explains both the domain and
the factor removed with it.

\subsection{A larger graph with the prescribed defects}
Start with the full dual graph of each separate panel. At seam $t$,
add a white connector $w_{t,j}$ joined to $R_j$ of panel $t$ and
$L_j$ of panel $t+1$, for $0\le j<n$. Its two edges have weight one.
The reference assignment pairs every ordinary white triangle
$D^t_{i,j}$ to $U^t_{i,j}$ and every connector to its preceding
$R_j$ in panel $t$. It covers every white vertex and every black
vertex except the $n$ final ports $R_j$ in panel $k$.
Its ordinary-edge weight product is
\begin{equation}
 \mathcal P=\prod_{t=1}^k\mathcal P_t,
 \qquad
 \mathcal P_t=\prod_{0\le i<j<n}
                [x_t(i,j)x_t(i+1,j+1)]^{-1}.
 \label{eq:reference-product}
\end{equation}

Make three types of deletion:
\begin{enumerate}
\item Delete $w_{t,j}$ for $j<\alpha_{t+1}$ at each intermediate seam.
These ports are prescribed exits rather than continuing connections.
\item Delete the initial black ports $L_j$ in panel $1$ for
$j=\alpha_1,\ldots,n-1$.
\item Delete the final black ports $R_j$ in panel $k$ for
$j=\alpha_{k+1},\ldots,n-1$.
\end{enumerate}
Call the resulting graph $\widehat G_p$. It has equally many black
and white vertices. Indeed, the full graph has black excess $n$;
connector deletions increase this to
\[
 n+\sum_{t=2}^k\alpha_t=2n-\alpha_1-\alpha_{k+1},
\]
and the two lists of black deletions have precisely that combined size.
Balance alone does not establish existence of a perfect matching.

\subsection{The matching--path correspondence, in both directions}
After deleting black vertices, some reference partners are no longer
in $\widehat G_p$. We therefore use the reference assignment as an
assignment in the ambient graph, rather than call it a matching of
the reduced graph.

Let $\mathscr W$ be the remaining white vertices, $\mathscr B$ the
remaining black vertices, and $r(w)$ the ambient reference partner
of $w\in\mathscr W$. The map $r$ is injective; put
$\mathscr D=r(\mathscr W)$. An actual perfect matching gives a
bijection $m:\mathscr W\to\mathscr B$. It therefore gives a bijection
\[
 f:\mathscr D\longrightarrow\mathscr B,
                         \qquad f(r(w))=m(w).
\]
If $f(b)=b$, the matching uses the reference edge at $b$.
Every other arrow $b\to f(b)$ is one of the two network arrows
\eqref{eq:networkarcs}, or a seam arrow from a port in one panel to
the corresponding port in the next. Nonfixed arrows strictly increase
$(t,i,-j)$ lexicographically. They cannot form directed cycles.
Because $f$ is a bijection, these arrows form disjoint directed paths
from $\mathscr D\setminus\mathscr B$ to
$\mathscr B\setminus\mathscr D$.

The two endpoint sets are explicit:
\[
 \mathscr D\setminus\mathscr B
       =\{L_j\text{ in panel }1:\alpha_1\le j<n\},
\]
\[
 \mathscr B\setminus\mathscr D
       =\{R_j\text{ in panel }t:0\le j<\alpha_{t+1},\ 1\le t\le k\}.
\]
The first set consists of deleted initial black partners of surviving
ordinary white triangles. The second consists of the intermediate
ports whose reference connectors were deleted, together with the
undeleted final ports. Thus these are exactly the sources and exits
used to define $L_p$.

Conversely, start from a disjoint family with these endpoints. Use
its directed arrows to define $f$ on the paths, and set $f(b)=b$
at every unused vertex of $\mathscr D\cap\mathscr B$. This gives a
bijection $\mathscr D\to\mathscr B$, hence a unique actual matching
by $m(w)=f(r(w))$. The two constructions are inverse.
Restoring outgoing seam arcs at the prescribed exits would not add
any disjoint families, as explained in Lemma~\ref{lem:multi-exit}.
The path set is therefore precisely the one counted by $L_p$.

For each white vertex, its actual edge weight divided by its
reference edge weight is the weight of the corresponding arrow;
a fixed point has ratio one. Multiplying over $\mathscr W$ yields
\begin{equation}
       Z_{\widehat G_p}=\mathcal P L_p.
 \label{eq:gk-before-peeling}
\end{equation}
The factors in $\mathcal P$ include reference edges whose black
endpoints were deleted: they are still part of the assignment $r$,
and the path ratios perform the required replacements.

\subsection{The graph for a spectral-edge target}
The matching--path identity also covers the spectral edge needed for
the applications in the introduction. Here write $m\ge2$ for the
number of panels. Take $1\le t<n$, put $a=n-t$, and set
$p=a e_1+t e_{m+1}$. Define $\widehat G_{m,n,t}$ from the larger split
graph just constructed: keep all panels, all ordinary white
triangles, and all seam connectors $w_{r,j}$, including $j=0$.
Delete only the initial black ports $L_j$ of panel~$1$ for $j\ge a$
and the final black ports $R_j$ of panel~$m$ for $j\ge t$.
For real fan data, write
\[
 b_r(j)=h((n-j)e_0+je_r),\qquad
 R_h(M)=-\sum_{[v,w]\text{ crossed by an ordinary edge of }M}
                          (h(v)+h(w)).
\]
Connector edges have score zero. Set
\begin{align}
 B_{m,n,t}(h)={}&b_1(n)+\sum_{j=1}^{t}b_{m+1}(j)
                 -\sum_{j=a+1}^{n}b_1(j)\notag\\
 &+\sum_{r=1}^{m}\sum_{0\le i<j<n}
                   \bigl(H_r(i,j)+H_r(i+1,j+1)\bigr).
 \label{eq:edge-raw-normalization}
\end{align}
\begin{corollary}[Raw matching formula on the sum edge]
\label{cor:spectral-edge}
For arbitrary compatible real fan data, $\widehat G_{m,n,t}$ has a
perfect matching, and
\begin{equation}
 h(a e_1+t e_{m+1})=B_{m,n,t}(h)
       +\max_{M\in\cM(\widehat G_{m,n,t})}R_h(M).
 \label{eq:edge-raw-matching}
\end{equation}
\end{corollary}
\begin{proof}
The target-minor and diagonal-factor identities
\eqref{eq:gk-target-minor}--\eqref{eq:gk-diagonal-factor} allow
zero-sized intermediate row blocks. Set
$\alpha=(a,0,\ldots,0,t)$. The source ports are $[a:n-1]$,
all intermediate exit sets are empty, and the final exits are
$[0:t-1]$. The matching--path correspondence before peeling therefore
gives \eqref{eq:gk-before-peeling} on exactly $\widehat G_{m,n,t}$.
Combining the two identities yields
\[
 X_p=\frac{Q_1(n)\mathcal E_p}{\mathcal P}
                        Z_{\widehat G_{m,n,t}}.
\]
Positivity of $X_p$ proves matching existence. With
$x_v=\exp(h(v)/\varepsilon)$, the scaled logarithm of the prefactor is
\eqref{eq:edge-raw-normalization}. Apply the finite logarithmic-limit argument proved in
Section~\ref{sec:tropical}.
\end{proof}
This uses the unpeeled split graph. It does not substitute zero
coordinates into the symmetric retained-graph formula of
Theorem~\ref{thm:general-k}.

We now return to the strictly positive target coordinates of
Theorem~\ref{thm:general-k} and simplify its larger graph by forced
peeling.

\subsection{Three forced regions}
The larger graph contains edges that occur in every matching.
An edge incident to a degree-one vertex is forced; deleting its two
endpoints gives a bijection of matching sets, with the edge weight
as a multiplicative factor. This assertion is valid even when the
matching sets are empty.

\paragraph{Left cap.}
In panel $1$, peel
\[
 D^1_{i,j}\text{--}U^1_{i+1,j},\qquad j-i>\alpha_1,
\]
processing increasing $i$ and, within a row, increasing $j$.
The black neighbors of $D_{i,j}$ are
$U_{i,j},U_{i+1,j},U_{i,j-1}$.
When $i=0$, its first and third neighbors are deleted initial ports.
When $i>0$, both were removed by the preceding $i$-row of cap edges.
Only $U_{i+1,j}$ remains, so the displayed edge is forced.

\paragraph{Right cap.}
In panel $k$, peel
\[
 D^k_{i,j}\text{--}U^k_{i,j},\qquad i\ge\alpha_{k+1},
\]
processing decreasing $i$ and then increasing $j>i$.
The neighbor $U_{i+1,j}$ was removed in a preceding row, or is a
deleted final port. The neighbor $U_{i,j-1}$ was removed at the
preceding $j$-step, or is a deleted final port. Only $U_{i,j}$ remains.

\paragraph{Red rectangles.}
In every panel $t$, peel
\begin{equation}
 U^t_{i,j}\text{--}D^t_{i,j+1},\qquad
 0\le i<\alpha_{t+1},\qquad 0\le j-i<\alpha_t.
 \label{eq:gk-red-rectangles}
\end{equation}
Process increasing $i$, then increasing $\delta=j-i$.
The other ordinary neighbors of $U_{i,j}$ are $D_{i,j}$, removed at
the preceding $\delta$-step when $\delta>0$, and $D_{i-1,j}$,
removed in the preceding $i$-row when $i>0$.
If $i=0$, its incoming connector has index $j<\alpha_t$ and was
deleted, or there is no incoming seam in the first panel.
If $i=j$, its outgoing connector has index $j<\alpha_{t+1}$ and was
deleted, or there is no outgoing seam in the last panel.
Thus only $D_{i,j+1}$ remains.

Each rectangle contains $\alpha_t\alpha_{t+1}$ red lozenges and is
disjoint from the outer cap peelings. The needed cells exist because
$\alpha_t+\alpha_{t+1}<n$, a consequence of strict positivity of the
other target coordinates. In the coordinates $(i,\delta)$ the region
is a rectangle; its removed corner produces the notch in each middle
panel.

\subsection{What remains after peeling}
Subtracting the displayed cell lists from the full panels gives
exactly the rules in \eqref{eq:cell-rules}. The surviving connectors
have indices $j\ge\alpha_{t+1}$. Thus the remaining graph is the
retained split graph defining $\cT_p$. Merging each connector gives
$G_p$ by the local bijection in Section~\ref{sec:setup}.
The only upper triangle touching both radial sides of a panel is
$U_{0,0}$, and it has been removed. Hence no surviving triangle
belongs to two seam pairs, so these local merges are independent.

Let $F_L,F_R$ be the products of the forced left- and right-cap
weights, and let $\rho_t$ be the product of forced red weights in
panel $t$. Put
\[
                      \mathcal F=F_LF_R\prod_{t=1}^k\rho_t.
\]
The peeling bijections give
$Z_{\widehat G_p}=\mathcal F Z_p$, so
\begin{equation}
                         Z_p=\frac{\mathcal P}{\mathcal F}L_p.
 \label{eq:gk-after-peeling}
\end{equation}
This establishes the second equality in the roadmap, including the
precise retained domain. It remains to understand the scalar factor.

\section{The weights: a local change and a boundary cancellation}
\label{sec:completion}
The paths determine the raw partition function, but the theorem uses
symmetric rhombus scores. There are two calculations to do. A local
change of weights explains the rhombus and singleton terms. A global
boundary cancellation explains the half-cap term and the absence of
extra notch terms.

\subsection{Triangle potentials turn raw scores into symmetric scores}
For the input height array define
\[
 \phi(U^t_{i,j})=\tfrac12[H_t(i,j+1)+H_t(i+1,j+1)],\qquad
 \phi(D^t_{i,j})=\tfrac12[H_t(i,j)+H_t(i+1,j)].
\]
Each is half the sum of the heights on that triangle's red side.
Give a seam connector with upper-endpoint index $j$ the potential
$-H_t(j,j)$. Write
\begin{equation}
 V_p(h)=\sum_{T\text{ retained}}\phi(T)
       -\sum_{t=1}^{k-1}\sum_{j=\alpha_{t+1}+1}^n H_t(j,j).
 \label{eq:potential-total}
\end{equation}
This quantity depends on the input and the retained graph, not on a
matching. A perfect matching covers every triangle vertex and every
connector vertex once. Thus adding the potentials of the endpoints
to every edge score changes every matching score by exactly $V_p(h)$.
This is the elementary matching \emph{gauge change} used here.

\begin{lemma}[The local gauge]\label{lem:gauge}
For a legal tiling $M\in\cT_p$, let
\[
 R_h(M)=-\sum_{[v,w]\text{ crossed by an ordinary edge of }M}
                                      (h(v)+h(w))
\]
be its raw score. Connector edges have raw score zero. Then
\begin{equation}
                    W_p^{\rf}(M;h)=R_h(M)+V_p(h).
 \label{eq:gauge}
\end{equation}
\end{lemma}
\begin{proof}
Check the gauge on one matched edge. For a red lozenge, the two
triangle potentials sum to the heights at the endpoints of its shared
side. They cancel its raw score, giving zero. For either other
orientation, subtracting the shared-side endpoint heights from the
two potentials leaves half the acute-vertex sum minus half the
obtuse-vertex sum, exactly \eqref{eq:bulk}.

For a seam singleton on the left, its triangle potential plus the
connector potential is
\[
 \tfrac12[H_t(j-1,j)+H_t(j,j)]-H_t(j,j)
                         =\vartheta^-_{t,j}.
\]
For a singleton on the right, compatibility gives
$H_{t+1}(0,j)=H_t(j,j)$, and the same calculation gives
\[
 \tfrac12[H_{t+1}(0,j)+H_{t+1}(1,j)]-H_t(j,j)
                         =\vartheta^+_{t,j}.
\]
Summing over all matched edges counts every potential once and proves
the identity. A merged matching is evaluated through its unique split
lift, so the singleton assignment is unambiguous.
\end{proof}
The seam choice affects the local singleton score, but not the total
added potential. This distinction is why a fixed triangle potential
can produce matching-dependent local scores.

\subsection{The positive normalization factor}
Return to positive variables $x_v$. For a retained triangle let its
multiplicative potential be the square root of the product of the
two variables on its red side. Let $\mathcal G_t$ be the product of
these factors over all retained triangles in panel $t$. Define
\begin{equation}
 \mathcal N_p=
 \sqrt{x_1(n-\alpha_1,n)x_k(\alpha_{k+1},n)}\,
 \frac{\displaystyle\prod_{t=1}^k\mathcal G_t}
      {\displaystyle\prod_{t=2}^{k}
                          \prod_{j=\alpha_t+1}^{n}Q_t(j)}.
 \label{eq:gk-normalization}
\end{equation}
The square root is the multiplicative half-cap term. The numerator
contains all triangle potentials; the denominator contains all
connector potentials, indexed by their shared radial side. In
particular, if $x_v=\exp(h(v)/\varepsilon)$ and
$\kappa_p(h)=\tfrac12[h(B_p)+h(C_p)]$, then
\begin{equation}
                   \mathcal N_p=\exp((\kappa_p(h)+V_p(h))/\varepsilon).
 \label{eq:N-log}
\end{equation}

\subsection{Why the red rectangles leave no notch term}
Let $\widetilde{\mathcal G}_t$ be the triangle product after cap
peeling but before removing the red rectangle. For a forced red pair
$U^t_{i,j}\cup D^t_{i,j+1}$, its two triangle factors multiply to
\[
 \sqrt{x_t(i,j+1)x_t(i+1,j+1)}\,
 \sqrt{x_t(i,j+1)x_t(i+1,j+1)}
                     =r(\text{its shared side})^{-1}.
\]
Therefore removing the rectangle gives
\begin{equation}
 \mathcal G_t=\widetilde{\mathcal G}_t\rho_t,
 \qquad
 \frac{\prod_t\mathcal G_t}{\mathcal F}
     =\frac{\prod_t\widetilde{\mathcal G}_t}{F_LF_R}.
 \label{eq:red-cancellation}
\end{equation}
Every variable contributed by a removed red pair cancels exactly,
including variables at its corner. This is the reason a notch does
not create an additional scalar correction. What remains is a
calculation on cap-peeled panels with no middle notch.

\subsection{The remaining boundary factors telescope}
Appendix~\ref{app:products} checks the three types of panel by
counting the exponent of each variable. We explain the global
cancellation here in logarithms, where products become sums.
Write
\[
 \ell_t(j)=\log Q_t(j),\quad
 b=\log x_1(n-\alpha_1,n),\quad
 c=\log x_k(\alpha_{k+1},n).
\]
Let $\mathcal F_t$ be the product of all forced weights in panel $t$
($F_L\rho_1$, $\rho_t$, or $F_R\rho_k$ according to its position), and
put
\[
 \Gamma_t=\log\mathcal G_t+\log\mathcal P_t-\log\mathcal F_t.
\]
The panel calculation, Lemma~\ref{lem:panel-cancel}, says
\begin{align}
 \Gamma_1&=\frac{\ell_2(n)-b}{2}
       +\sum_{j=1}^{n-1}\ell_2(j)
       -\sum_{j=\alpha_1+1}^{n-1}\ell_1(j),\notag\\
 \Gamma_t&=\frac{\ell_t(n)+\ell_{t+1}(n)}2
       +\sum_{j=1}^{n-1}\ell_{t+1}(j),&&1<t<k,\notag\\
 \Gamma_k&=\frac{\ell_k(n)-c}{2}
       +\sum_{j=1}^{\alpha_{k+1}}\ell_{k+1}(j).
 \label{eq:panel-log}
\end{align}
The negative cap halves $-b/2,-c/2$ cancel the logarithm of the cap square root in
$\mathcal N_p$. Every internal top endpoint $\ell_t(n)$ occurs in
two neighboring panels with coefficient $1/2$. Thus
\begin{equation}
 \frac{b+c}{2}+\sum_{t=1}^k\Gamma_t
 =\sum_{t=2}^k\sum_{j=1}^n\ell_t(j)
   +\sum_{j=1}^{\alpha_{k+1}}\ell_{k+1}(j)
   -\sum_{j=\alpha_1+1}^{n-1}\ell_1(j).
 \label{eq:gk-before-seam-cancellation}
\end{equation}
This includes $k=2$: then the two endpoint halves come from the first
and last panels, with no middle-panel term.

The denominator of \eqref{eq:gk-normalization} now subtracts
$\sum_{t=2}^k\sum_{j=\alpha_t+1}^n\ell_t(j)$.
Each internal full radial sum becomes its prefix
$\sum_{j=1}^{\alpha_t}\ell_t(j)$. The resulting logarithm is
\[
 \sum_{t=2}^{k+1}\sum_{j=1}^{\alpha_t}\ell_t(j)
       -\sum_{j=\alpha_1+1}^{n-1}\ell_1(j)
                         =\log(Q_1(n)\mathcal E_p).
\]
We have established the exact normalization identity
\begin{equation}
 \boxed{\mathcal N_p\frac{\mathcal P}{\mathcal F}
                                      =Q_1(n)\mathcal E_p.}
 \label{eq:gk-full-cancellation}
\end{equation}
No unlisted boundary factor remains.

\subsection{Assembling the positive identity}
The two descriptions of $L_p$ were
\[
 X_p=Q_1(n)\mathcal E_pL_p,\qquad
 Z_p=\frac{\mathcal P}{\mathcal F}L_p.
\]
Together with \eqref{eq:gk-full-cancellation}, they give
$X_p=\mathcal N_pZ_p$, proving \eqref{eq:positive-main}.
Since $X_p>0$ and $\mathcal N_p>0$, the partition function $Z_p$ is
positive. Therefore the retained graph actually has a perfect
matching. This proves existence after the bijections and cancellations,
without assuming it at any earlier step.

There is a useful stronger way to display the result. Put
$x_v=\exp(h(v)/\varepsilon)$ for $\varepsilon>0$, and call the positive
recurrence value $X_p(\varepsilon)$. From the local gauge and
\eqref{eq:N-log} we obtain
\begin{equation}
 \boxed{\displaystyle
 X_p(\varepsilon)=
  e^{\kappa_p(h)/\varepsilon}
  \sum_{M\in\cT_p}e^{W_p^{\rf}(M;h)/\varepsilon}.}
 \label{eq:symmetric-partition}
\end{equation}
Indeed $Z_p=\sum_Me^{R_h(M)/\varepsilon}$ and
$W_p^{\rf}(M;h)=R_h(M)+V_p(h)$.
Equation~\eqref{eq:symmetric-partition} is the positive partition identity
in exactly the weights of the theorem. The final step is now a finite
log-sum-exp limit.

\section{Tropicalization and completion of the proof}\label{sec:tropical}
There are two limits to justify: the positive recurrence becomes the
tropical recurrence, and the matching partition function becomes a
maximum. Both use the elementary inequality
\begin{equation}
 \max(A,B)\le\varepsilon\log(e^{A/\varepsilon}+e^{B/\varepsilon})
             \le\max(A,B)+\varepsilon\log2,
                  \qquad \varepsilon>0.
 \label{eq:softmax-two}
\end{equation}
It follows by factoring out $e^{\max(A,B)/\varepsilon}$; the remaining
factor lies between one and two.

\subsection{The recurrence limit exists and is unique}
For every lattice point $q$ set
$h_\varepsilon(q)=\varepsilon\log X_q(e^{h/\varepsilon})$.
At a fan point this is exactly its prescribed height. Apply logs to
the determining update \eqref{eq:determining-update}. If its five
predecessor values converge, \eqref{eq:softmax-two} shows that its
new value converges to the corresponding maximum-minus-partner
update. Induction in the terminating order of
Section~\ref{sec:flags} proves convergence at every point. Denote
the limit by $h(q)$.

The positive extension satisfies all ordered octahedron relations.
Taking scaled logarithms of each relation and using
\eqref{eq:softmax-two} proves \eqref{eq:tropical-OR} for the limit.
Any tropical extension must obey the same determining updates and
have the same seeds, so the same induction proves uniqueness.
Thus the notation $h(p)$ in Theorem~\ref{thm:general-k} is justified
for arbitrary compatible real input.

\subsection{A finite partition function becomes its maximum}
\begin{proof}[Proof of Theorem~\ref{thm:general-k}]
The matching set has already been shown to be nonempty. It is finite,
so let $W_* =\max_{M\in\cT_p}W_p^{\rf}(M;h)$. Factoring out its
largest exponential gives
\begin{equation}
 W_*\le\varepsilon\log\sum_{M\in\cT_p}
                      e^{W_p^{\rf}(M;h)/\varepsilon}
             \le W_*+\varepsilon\log|\cT_p|.
 \label{eq:softmax-finite}
\end{equation}
Take $\varepsilon\log$ of \eqref{eq:symmetric-partition} and send
$\varepsilon\downarrow0$. The left side tends to the unique tropical
recurrence value; the cap term is constant; and
\eqref{eq:softmax-finite} sends the remaining term to $W_*$. Therefore
\[
                h(p)=\tfrac12[h(B_p)+h(C_p)]+W_*.
\]
The split-to-merged bijection also gives a perfect matching on $G_p$.
This proves every assertion of the theorem.
\end{proof}
All limits in this proof are at fixed $k,n$ on finite graphs. No
large-size limit, random input, concavity, or hive inequality is needed.
The simulations in Section~\ref{sec:gue-checks} test the same identity
on a particular class of inputs.

\section{GUE-based numerical checks for four, five, and six panels}
\label{sec:gue-checks}

The theorem has been proved for arbitrary compatible real heights.
The following independent numerical comparisons check its implementation
on GUE-derived hive data at general strictly positive targets. They
supplement the proof and the four-panel illustration in
Figure~\ref{fig:four-panel-example}.

\subsection{Input arrays and independent computations}
For each $k\in\{4,5,6\}$ we draw $k$ independent Hermitian matrices
\[
 X_t=\frac{s_t}{2\sqrt n}(Z_t+Z_t^*),
\]
where the real and imaginary entries of each $Z_t$ are independent
standard normal variables. Thus the uncentered matrices have
$\mathbb E\Tr(X_t^2)/n=s_t^2$. Half of the sampled tuples are used
unchanged; for the other half, each matrix is replaced by its traceless
projection $X_t-n^{-1}\Tr(X_t)I$. These latter trials are Gaussian
projections of GUE, rather than unconditioned GUE matrices.

The four scale families are: all scales equal to one; scales linearly
spaced from $0.45$ to $1.85$; scales geometrically spaced from $2$ down
to $0.2$; and independent uniform scales in $[0.3,2.1]$. Write
$X_t^{[j]}$ for the leading $j\times j$ minor and order its eigenvalues
decreasingly. With $\Lambda_q=g((n+1)/2-q)$, the compatible panel
heights are
\begin{equation}
 H_t(i,j)=\sum_{q=1}^j\left(\Lambda_q+
                    \sum_{s<t}(X_s)_{qq}\right)
            +\sum_{q=1}^i\lambda_q(X_t^{[j]}).
 \label{eq:gue-input-heights}
\end{equation}
Compatibility follows from the identity between the trace of a minor
and the sum of its eigenvalues. We choose
\[
 g_0=10\left(1+\sum_{t=1}^k\|X_t\|_{\rm op}\right)
\]
and test both $g=g_0$ and $g=2.75g_0$ on the same matrices. The large
separation realizes genuine hive panels. Since $\sum_q\Lambda_q=0$,
the contribution of this auxiliary sequence to a site with zeroth
coordinate zero vanishes; comparing the two gaps also checks this
cancellation numerically.

For each target $p=(0,\alpha_1,\ldots,\alpha_{k+1})$, three quantities
are evaluated separately:
\begin{enumerate}
\item The tropical recurrence, by a target-only recursive evaluator
using decreasing support span and endpoint mass. This evaluator does
not use the matching graph or the flag-minor formula.
\item The raw matching optimum on the graph assembled from the retained
atomic triangles, found by bipartite linear assignment and combined
with its normalization.
\item The stated symmetric score on that optimizing matching, computed
directly from the two cap heights, nonred half-rhombus weights, and
explicitly assigned seam singletons.
\end{enumerate}
The third calculation also verifies the number and assignment of the
retained seam singletons. The comparison is between the recurrence
and its matching expression on the \emph{same} input arrays. It makes
no pathwise identification with eigenvalues of the literal sampled
matrix sum.

\subsection{Scope and observed errors}
For each of the five sizes listed in Table~\ref{tab:gue-checks}, we
draw twelve independent matrix tuples: six uncentered and six
traceless. The selected targets include a balanced positive tuple,
every tuple with all excess mass concentrated in one coordinate, and
additional random positive compositions, up to twelve distinct targets
per size. The smallest sizes have fewer possible targets. The same
selected targets are checked for every matrix tuple at that size.

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}clrrr@{}}
\toprule
$k$ & Matrix sizes $n$ & Target cases & Max. raw error & Max. symmetric error\\
\midrule
4 & $5,6,8,12,14$  & 504 & $4.40\times10^{-10}$ & $1.58\times10^{-11}$\\
5 & $6,7,9,12,14$  & 516 & $7.21\times10^{-10}$ & $2.38\times10^{-11}$\\
6 & $7,8,10,12,14$ & 528 & $1.44\times10^{-9}$  & $7.50\times10^{-11}$\\
\bottomrule
\end{tabular}
\caption{Fresh GUE-based checks of the general positive-target identity.
Each row uses sixty independent matrix tuples. A target case means one
matrix tuple and one target; each case is evaluated at both auxiliary
gaps. Errors are absolute differences from the independent recurrence
evaluation, maximized over both gaps.}
\label{tab:gue-checks}
\end{table}

All checks passed. In total there are $180$ independent matrix tuples,
$1548$ target cases, and $3096$ evaluations with a specified auxiliary
gap. The worst scaled errors, with denominator equal to the maximum
of one and the absolute values of the three answers, are
$7.97\times10^{-11}$ for the raw matching expression and
$3.79\times10^{-12}$ for the direct symmetric score. Changing the
gap on identical matrices changes the recurrence value by at most
$3.44\times10^{-11}$ and the direct symmetric score by at most
$4.26\times10^{-11}$. The larger errors in the raw expression are
consistent with cancellation of its large auxiliary-height terms.

These are finite binary64 computations, not exact arithmetic or a proof
for untested sizes. The tolerance used by the script is the larger of
$5\times10^{-8}$ and $512$ machine epsilons times an absolute-sum scale
for the raw arithmetic. All observed discrepancies are substantially
below that tolerance.

\paragraph{Reproduction.}
The supplied script
\texttt{gue\_general\_fan\_checks.py} uses NumPy's default random
generator with fixed seed $202610310417$. The recorded run used
Python~3.12.1, NumPy~2.0.0, and SciPy~1.14.0. Its accompanying JSON
contains every score, target, scale, centering flag, gap, graph count,
and source-file hash. The experiment directory contains all local
dependencies and instructions. No external data are needed.

\appendix
\section{The finite-product calculation}\label{app:products}
This appendix proves the panel calculation used in
\eqref{eq:panel-log}. It is a variable-by-variable check. The purpose
of recording it is to account for the cap endpoints and all boundary
indices, rather than infer them from an interior formula.

\subsection{The products to be compared}
For $a=\alpha_1$ and $r=\alpha_{k+1}$, the forced cap products are
\begin{align*}
 F_L&=\prod_{\substack{0\le i<j<n\\j-i>a}}
          [x_1(i+1,j)x_1(i+1,j+1)]^{-1},\\
 F_R&=\prod_{r\le i<j<n}
          [x_k(i,j)x_k(i+1,j+1)]^{-1}.
\end{align*}
The red-rectangle product is
\[
 \rho_t=\prod_{i=0}^{\alpha_{t+1}-1}
         \prod_{\delta=0}^{\alpha_t-1}
 [x_t(i,i+\delta+1)x_t(i+1,i+\delta+1)]^{-1}.
\]
The reference product $\mathcal P_t$ is defined in
\eqref{eq:reference-product}; $\widetilde{\mathcal G}_t$ includes
triangles after cap peeling and before red-rectangle peeling.

\begin{lemma}[Panel cancellation]\label{lem:panel-cancel}
These cap-peeled products satisfy
\begin{align}
 \frac{\widetilde{\mathcal G}_1\mathcal P_1}{F_L}
 &=\sqrt{\frac{Q_2(n)}{x_1(n-\alpha_1,n)}}
    \frac{\prod_{j=1}^{n-1}Q_2(j)}
         {\prod_{j=\alpha_1+1}^{n-1}Q_1(j)},\notag\\
 \widetilde{\mathcal G}_t\mathcal P_t
 &=\sqrt{Q_t(n)Q_{t+1}(n)}\prod_{j=1}^{n-1}Q_{t+1}(j),
                                     &&1<t<k,\notag\\
 \frac{\widetilde{\mathcal G}_k\mathcal P_k}{F_R}
 &=\sqrt{\frac{Q_k(n)}{x_k(\alpha_{k+1},n)}}
                      \prod_{j=1}^{\alpha_{k+1}}Q_{k+1}(j).
 \label{eq:panelcancel}
\end{align}
\end{lemma}

\subsection{Triangle incidence gives the exponents}
\begin{proof}
Work in one panel, omitting its subscript on $x$. Interpret every
triangle-membership indicator as zero when its indices are invalid.
The exponent of $x(i,j)$ in a triangle-potential product is
\begin{equation}
 \frac12\left(
 \mathbf1_{U_{i,j-1}}+\mathbf1_{U_{i-1,j-1}}
 +\mathbf1_{D_{i,j}}+\mathbf1_{D_{i-1,j}}\right).
 \label{eq:triangle-incidence}
\end{equation}
These are exactly the four triangles whose red side has $(i,j)$ as
an endpoint. This formula includes boundary points by the zero-outside-range
convention.

Put $\delta=j-i$. For $j\ge1$, substituting the cap-peeled triangle
sets into \eqref{eq:triangle-incidence} gives
\begin{align*}
 g_L&=\tfrac12(1+\mathbf1_{j<n})
    (\mathbf1_{i<j,\,\delta\le a}+\mathbf1_{i>0,\,\delta<a}),\\
 g_M&=\tfrac12(1+\mathbf1_{j<n})
    (\mathbf1_{i<j}+\mathbf1_{i>0}),\\
 g_R&=\tfrac12(1+\mathbf1_{j<n})
    (\mathbf1_{i<j,\,i<r}+\mathbf1_{i>0,\,i\le r}).
\end{align*}
Here $L,M,R$ mean first, middle, and last panel, respectively.
The reference product contributes exponent $-p_{i,j}$, where
\[
 p_{i,j}=\mathbf1_{i<j,\,j<n}+\mathbf1_{0<i<j}.
\]
Dividing by the forced cap products contributes $f_L$ or $f_R$:
\begin{align*}
 f_L&=\mathbf1_{i>0,\,j<n,\,\delta\ge a}
        +\mathbf1_{0<i<j,\,\delta>a},\\
 f_R&=\mathbf1_{r\le i<j,\,j<n}+\mathbf1_{r<i<j}.
\end{align*}
For example, the two terms in $f_L$ record the occurrences of $x(i,j)$
as the first or second endpoint variable of a left-cap forced edge.

The residual exponents $g_L-p+f_L$, $g_M-p$, and $g_R-p+f_R$ are
listed in Table~\ref{tab:exponents}. The five rows partition all
panel vertices. In the first row the displayed indicators cancel
in pairs, giving zero. On the two radial sides they leave the stated
prefix or tail indicators. At $j=n$ the factor $1+\mathbf1_{j<n}$
drops from two to one, leaving the endpoint halves. The origin has
no incident red side and has exponent zero. These observations, or
direct substitution in each row, give every table entry.

\begin{center}\begin{minipage}{\linewidth}\centering\small
\captionsetup{hypcap=false}
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}lccc@{}}
\toprule
Vertex & First panel & Middle panel & Last panel\\
\midrule
$0<i<j<n$ & $0$ & $0$ & $0$\\
$(0,j),\ 1\le j<n$ & $-\mathbf1_{j>a}$ & $0$ & $0$\\
$(j,j),\ 1\le j<n$ & $1$ & $1$ & $\mathbf1_{j\le r}$\\
$(i,n),\ 0\le i\le n$
 & $\frac12\mathbf1_{i=n}-\frac12\mathbf1_{i=n-a}$
 & $\frac12\mathbf1_{i=0}+\frac12\mathbf1_{i=n}$
 & $\frac12\mathbf1_{i=0}-\frac12\mathbf1_{i=r}$\\
$(0,0)$ & $0$ & $0$ & $0$\\
\bottomrule
\end{tabular}
\captionof{table}{Exponents remaining after triangle, reference, and forced-cap
factors are combined. All unspecified variable exponents vanish.}
\label{tab:exponents}
\end{minipage}\end{center}

In the first panel, $(0,j)$ is $Q_1(j)$ and $(j,j)$ is $Q_2(j)$;
in a middle panel they are $Q_t(j),Q_{t+1}(j)$; in the last they are
$Q_k(j),Q_{k+1}(j)$. Reading the table as powers of these variables
gives exactly the three products in \eqref{eq:panelcancel}.
Strict positivity of the target coordinates ensures
$1\le a,r<n$, so the exceptional cap points in the top-boundary row
do not coincide with its radial endpoints. This also covers $a=1$,
$r=1$, and every empty product. The lemma follows.
\end{proof}

By \eqref{eq:red-cancellation}, $\mathcal G_t/\rho_t
=\widetilde{\mathcal G}_t$. Taking logarithms of
\eqref{eq:panelcancel} therefore proves precisely
\eqref{eq:panel-log}, including the red rectangles that had been
removed from each panel.

\section{The formal proof and its certificate}\label{sec:lean}
The proof in the main text is self-contained. The accompanying Lean~4
development independently checks its mathematical constructions and
Theorem~\ref{thm:general-k}, including the construction of the recurrence extension from arbitrary compatible real
fan data. The certificate also covers uniqueness for all ordered
quadruples in the multidimensional recurrence,
Corollary~\ref{cor:translated}, and existence of a perfect matching on
the seam-merged graph $G_p$.

\paragraph{The principal statement.}
The source file \texttt{FanIdentity/Full/FanTheorem.lean} contains
\begin{center}
\texttt{general\_fan\_identity\_from\_seed\_data}.
\end{center}
Its parameters use $k=m+2$, so $m\in\Z_{\ge0}$ covers every $k\ge2$.
The array \texttt{a} records
$(\alpha_1,\ldots,\alpha_{k+1})$ starting at index zero.
The only hypotheses are positivity of these coordinates and their sum
being $n$; the seed heights are arbitrary real numbers on the fan.
Shared-edge compatibility is built into their common coordinate
representation. The conclusion \texttt{FanFormula} asserts an actual
maximizing matching of the stated retained split graph, together with
\eqref{eq:general-k-identity}. Every cap, rhombus, and singleton score
uses the original seed heights. No path identity, determinant identity,
matching-existence statement, normalization formula, or genericity
condition is supplied as a hypothesis.

\paragraph{Verified ingredients.}
The development proves the concrete triangular-network chamber minors,
ordered flag-determinant identities, all octahedron relations, the
matching--path bijection and its inverse, determinant signs, forced
peelings, all local weights, the cap/seam normalization, and the finite
log-sum-exp limit. The legal tilings $\cT_p$ are represented by the split
graph defined in Section~\ref{sec:setup}. A separate explicit construction sends its
matchings to matchings of the seam-merged graph, proving the asserted
nonemptiness of $\cM(G_p)$. The numerical experiments in the preceding
section are independent of the formal proof.

\paragraph{Certificate and reproduction.}
The separately available archive contains all project sources, pinned dependency
versions, a source-hash manifest, verification scripts, and the completed
build and kernel-dependency reports. The Lean sources and the archive
\texttt{general-fan-lean-certificate.zip} are available at
\begin{center}
\url{https://github.com/harius80/general-fan-identity}.
\end{center}
After installing Lean through
\texttt{elan}, unpack it and run, from its \texttt{lean} directory,
\begin{verbatim}
lake exe cache get
sh verify.sh
\end{verbatim}
The versions are Lean~4.26.0 and Mathlib~v4.26.0, with all dependency
revisions pinned in \texttt{lake-manifest.json}. A first run downloads
these public dependencies; it requires no private source files.
The script rebuilds the proof, prints its principal statements, audits
the transitive axioms of every imported public theorem in the project,
and checks all recorded source hashes. The permitted axioms are only
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
There are no \texttt{sorry} or \texttt{admit} proof holes, added axioms,
or \texttt{native\_decide} shortcuts in the project. The principal certified symmetric theorem assumes strictly positive
non-apex target coordinates. The sampling algorithm and probability
laws in Sections~\ref{sec:sampling} and~\ref{sec:spectral-density}
are mathematical applications, not
additional formal statements claimed for this certificate.

\section{The cloud of the fan boundary}\label{app:fan-cloud}
This appendix identifies the cloud needed to apply the
Lam--Postnikov consistency theorem to the entire simplex.

\begin{lemma}[The fan cloud is the full simplex]\label{lem:fan-cloud}
Let $k\ge2$ and $n\ge1$, and let $L_n$ be the loop
\[
 ne_0\longrightarrow ne_1\longrightarrow\cdots
 \longrightarrow ne_{k+1}\longrightarrow ne_0,
\]
with each side subdivided into $n$ unit root steps. Then
\[
 \operatorname{cloud}(L_n)=\Delta_{k+1}(n).
\]
More precisely, every $q\in\Delta_{k+1}(n)$ is a vertex of a
membrane with boundary $L_n$ that projects bijectively onto the
polygon bounded by the Coxeter-plane projection of $L_n$.
\end{lemma}

\begin{proof}
Let $\pi(e_j)=u_j$, where $u_0,\ldots,u_{k+1}$ are the vertices
of a regular polygon in clockwise order, and put
$P=\operatorname{conv}(u_0,\ldots,u_{k+1})$. Thus $\pi(L_n)$
bounds $nP$. A membrane projecting bijectively onto this polygon,
with the prescribed boundary orientation, is semisimple and hence
minimal by \cite[Theorem~27.4]{LamPostnikov}.

We prove the stronger assertion by induction on $n$. When $n=1$,
every lattice point is a boundary vertex; any fan triangulation
provides the required membrane. Suppose $n\ge2$ and choose an index
$i$ with $q_i>0$. By induction, a membrane $M'$ with boundary $L_{n-1}$
contains $q-e_i$ and projects bijectively onto $(n-1)P$.
Its translate $e_i+M'$ contains $q$ and projects bijectively onto
\[
 P_{\mathrm{in}}=u_i+(n-1)P.
\]
This polygon is the image of $nP$ under the homothety with center
$nu_i$ and ratio $(n-1)/n$.

For each cyclic edge $(j,j+1)$ not incident to $i$, attach the strip
\[
 Q_j=\operatorname{conv}\bigl(
 ne_j,\ ne_{j+1},\ e_i+(n-1)e_{j+1},\ e_i+(n-1)e_j\bigr),
\]
where indices are read modulo $k+2$. This is the portion between
coordinate levels $x_i=0$ and $x_i=1$ of the triangular face
$\operatorname{conv}(ne_i,ne_j,ne_{j+1})$.
Its standard triangular lattice subdivision has $2n-1$ unit
triangles, each of whose edge vectors is a root $e_a-e_b$.

The projected strips have disjoint interiors and fill the region
between $P_{\mathrm{in}}$ and $nP$: they are the outer strips in the
fan triangulation of $nP$ with apex $nu_i$. Their inner edges are
exactly the corresponding boundary edges of $e_i+M'$, and adjacent
strips meet along the segments
$[ne_j,e_i+(n-1)e_j]$. On the two sides incident to $nu_i$, the
remaining boundary segments join the inner polygon to the outer
vertices. Consequently, gluing the triangulated strips to $e_i+M'$
produces a membrane with boundary $L_n$ that projects bijectively
onto $nP$. It contains $q$, so it is the required minimal membrane.
This proves $\Delta_{k+1}(n)\subseteq\operatorname{cloud}(L_n)$.

For the reverse inclusion, the simplex
$\operatorname{conv}(ne_0,\ldots,ne_{k+1})$ is the polypositroid
associated with $L_n$. Every minimal membrane with this boundary
lies in that simplex by \cite[Corollary~26.7]{LamPostnikov}.
Its vertices are integral, so they belong to $\Delta_{k+1}(n)$.
\end{proof}


\begin{thebibliography}{99}
\bibitem{DKK}
V.~I.~Danilov, A.~V.~Karzanov, and G.~A.~Koshevoy,
\emph{Tropical Pl\"ucker functions and their bases},
in \emph{Tropical and Idempotent Mathematics}
(G.~L.~Litvinov and S.~N.~Sergeev, eds.),
Contemp.\ Math.\ \textbf{495}, Amer.\ Math.\ Soc., Providence, RI,
2009, 127--158.
\href{https://alexander-karzanov.net/Publications/08_TP_for_Litv2.pdf}{Author's version}.

\bibitem{DKKpreprint}
V.~I.~Danilov, A.~V.~Karzanov, and G.~A.~Koshevoy,
\emph{On bases of tropical Pl\"ucker functions},
preprint, version~2 (2008).
\href{https://arxiv.org/abs/0712.3996v2}{arXiv:0712.3996v2}.
This version contains the Boolean lifting and regular-flow construction
used above; its section and equation numbers differ from the published
version~\cite{DKK}.

\bibitem{Speyer}
D.~E.~Speyer, \emph{Perfect matchings and the octahedron recurrence},
J.~Algebraic Combin. \textbf{25} (2007), 309--348.
\href{https://doi.org/10.1007/s10801-006-0039-y}{doi:10.1007/s10801-006-0039-y}.
\bibitem{LamPostnikov}
T.~Lam and A.~Postnikov,
\emph{Polypositroids},
Forum of Mathematics, Sigma \textbf{12} (2024), Paper No.~e42, 67~pp.
\href{https://doi.org/10.1017/fms.2024.11}{doi:10.1017/fms.2024.11}.

\bibitem{HenriquesSpeyer}
A.~Henriques and D.~E.~Speyer,
\emph{The multidimensional cube recurrence},
Adv.\ Math.\ \textbf{223} (2010), no.~3, 1107--1136.
\href{https://arxiv.org/abs/0708.2478}{arXiv:0708.2478}.

\bibitem{NarOR}
H.~Narayanan,
\emph{Limit of the octahedron recurrence with GUE boundary data},
preprint (2026).
\href{https://arxiv.org/abs/2610.09121v1}{arXiv:2610.09121v1}.
\bibitem{KTW}
A.~Knutson, T.~Tao, and C.~Woodward,
\emph{A positive proof of the Littlewood--Richardson rule using the
 octahedron recurrence},
Electron.\ J.\ Combin.\ \textbf{11} (2004), no.~1, Research Paper~61.
\href{https://doi.org/10.37236/1814}{doi:10.37236/1814}.

\bibitem{CZ}
R.~Coquereaux and J.-B.~Zuber,
\emph{From orbital measures to Littlewood--Richardson coefficients
 and hive polytopes},
Ann.\ Inst.\ Henri Poincar\'e D \textbf{5} (2018), no.~3, 339--386.
\href{https://doi.org/10.4171/AIHPD/57}{doi:10.4171/AIHPD/57}.

\bibitem{GN}
A.~Gangopadhyay and H.~Narayanan,
\emph{On the randomized Horn problem and the surface tension of hives},
preprint (2024), version~5 (2026).
\href{https://arxiv.org/abs/2410.12619v5}{arXiv:2410.12619v5}.

\bibitem{NST}
H.~Narayanan, S.~Sheffield, and T.~Tao,
\emph{Sums of GUE matrices and concentration of hives from correlation
 decay of eigengaps},
Probab.\ Theory Related Fields \textbf{190} (2024), 1121--1165.
\href{https://doi.org/10.1007/s00440-023-01250-4}{doi:10.1007/s00440-023-01250-4}.

\bibitem{Olshanski}
G.~Olshanski,
\emph{The Gelfand--Tsetlin graph and Markov processes},
Proceedings of the International Congress of Mathematicians,
Seoul 2014, Vol.~IV, 431--453.
\href{https://arxiv.org/abs/1404.3646}{arXiv:1404.3646}.

\end{thebibliography}
\end{document}